\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Exactness tests for split presentations and marked word trees},
  pdfauthor={Fereydoun Memarzanjany},
  pdfsubject={Group Theory (math.GR), Geometric Topology (math.GT). MSC 2020: 20F05, 20E05, 20E06, 20C07, 57M07},
  pdfkeywords={Split group presentations, locally indicable groups, free subgroup extensions, Dehn area, word-labelled oriented trees, HNN transfer filtration, Fox free differential calculus}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\AK}{\mathrm{AK}}
\newcommand{\BS}{\mathrm{BS}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\w}[1]{\mathtt{#1}}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Area}{Area}

\begin{document}
\raggedbottom
\title[Exactness tests for split presentations and marked trees]{Exactness tests for split presentations and marked word trees}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
Consider a split presentation with $d\ge2$ free slots, $n\ge1$ extra generators and $n$ relators that vanish on deleting the extra generators. Under local indicability we construct words that vanish for a trivial retraction kernel and otherwise freely extend the slots by any prescribed finite number of generators. The words depend only on that number, $n$ and the slot-letter count. Exactness is equivalent to a zero signed-fold bit at some finite radius. For the specified normalization no elementary bound on that radius exists, even for exact two-slot identity readout with tip Jacobian $-I_2$. Given a finite exact marked word tree and a marked quotient $A\rtimes_L\mathbb{Z}$ with $A$ nonzero torsion-free abelian and $1-L$ injective, we construct exact and inexact stars agreeing through prescribed Fox and transfer orders. The inexact kernel is nontrivial and acyclic with trivial images in all finite, compact Hausdorff and finite-dimensional linear groups.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Given a surjection $q\colon S\twoheadrightarrow G$, we call the presentation with this map \emph{exact} if $K=\ker q$ is trivial. Which tests detect exactness? We consider two kinds of presentations. The first arises from lifts of balanced presentations in the Andrews--Curtis problem~\cite[pp.~192--193]{AC1965}, including $\AK(3)$ and $P_1$~\cite{AK1985,MM2001}. The lifts retract onto a free group. Even identical first Fox matrices over its group ring and identical assignments in every finite group can coexist with different answers to the exactness question. The second kind consists of deficiency-one presentations on word-labelled trees, related to ribbon groups by Friedl and Teichner~\cite[Theorem~2.1, p.~2135]{FT2005}. For these we compare successive transfers of relations between two subgroups and higher Fox derivatives. The inexact examples below have acyclic kernels.

Throughout, $[a,b] = a b a^{-1} b^{-1}$ in any group, uppercase letters in literal word strings denote inverses ($A = a^{-1}$, $B = b^{-1}$, $U = u^{-1}$, $V = v^{-1}$, $X = x^{-1}$, $Y = y^{-1}$), and left Fox derivations $\partial_x \colon \Z F \to \Z F$ on a free group ring satisfy $\partial_x(u v) = (\partial_x u)\varepsilon(v) + u\,\partial_x v$ with augmentation $\varepsilon \colon \Z F \to \Z$~\cite[(1.2), p.~549 and (2.1), p.~550]{Fox1953}.

\subsection*{Summary of main results}
Our first group of results (Sections~\ref{sec:word} and~\ref{sec:radius}) addresses \emph{square split presentations}
\[
  S = \br{X, z_1,\dots,z_n \mid \rho_1,\dots,\rho_n}, \qquad X = \{x_1,\dots,x_d\}, \qquad d \ge 2,
\]
in which deleting $z_1,\dots,z_n$ maps every relator $\rho_i$ to~$1$ in $F = F(X)$, inducing a retraction $q_X \colon S \twoheadrightarrow F$ with defect kernel $K = \ker(q_X)$.

\begin{enumerate}
\item \emph{Universal free-extension words under local indicability (Section~\ref{sec:word}).} Assuming $S$ is locally indicable (every nontrivial finitely generated subgroup surjects onto~$\Z$), Theorem~\ref{thm:univ} constructs for each $\ell \ge 1$ an explicit tuple of address-guarded words $w_1,\dots,w_\ell \in \ker(F(X \cup Z) \twoheadrightarrow F(X))$ depending \emph{only} on $\ell$, $n$ and the total number $M - n$ of occurrences of slot letters $X^{\pm 1}$ in $\rho_1,\dots,\rho_n$: if $K = \{1\}$ then every $w_t = 1$ in~$S$, whereas if $K \neq \{1\}$ then $x_1,\dots,x_d,w_1,\dots,w_\ell$ freely generate a subgroup of rank $d + \ell$ in~$S$. The proof embeds $\Q S$ into its Hughes-free division ring $D'$ via Jaikin-Zapirain and L\'opez-\'Alvarez~\cite[Corollaries~6.3 and~6.7, pp.~1771--1773]{JL2020}, forms the left vector space $V = D \otimes_{\Q K} I_K$ over the division closure $D$ of $\Q K$ with semilinear $F$-action, glues suffix subspaces along the right Cayley tree of~$F$, and uses four-letter address guards ($\w{xxxy}$, $\w{yyyx}$) to isolate $M$ private tail edges. Corollary~\ref{cor:room-li} records the specialization to matched and ordinary admissible \texttt{Room} systems ($d \ge 2$ data slots, $m \ge 0$ ancillas, $d$ tips) whose erased base presents the trivial group, using contractibility of the tip-completed two-complex together with the subcomplex local-indicability theorem stated by Bartholdi, Ionin, Kuzminskiy, and Mikhailov~\cite[Corollary~B, p.~1]{BIKM2026}. Proposition~\ref{prop:bits} derives monotone $\Z/2\Z$ parity-fold bits $P_R \in \{0,1\}$ on radius-$R$ ambient subgroups $H_R$ satisfying $K \neq \{1\} \iff (\forall R \ge 0)\, P_R = 1$, and Proposition~\ref{prop:plateau} contrasts them with a three-outcome ball-suffix rank test (using Day~\cite[Theorem~1.1]{Day2014} and Stallings~\cite{Stallings1983}) that avoids local indicability at the price of a possible inconclusive basis failure.
\item \emph{Nonelementary parity-fold radius and fixed-width inexact mates (Section~\ref{sec:radius}).} Does the first certifying radius admit an elementary upper bound in input word length? Theorem~\ref{thm:depth} proves that it does not, even on exact ordinary \texttt{Room(2,0)} presentations at identity readout $(x,y)$ whose evaluated first Fox Jacobian is $(I_2, -I_2)$. Embedding the iterated power-area words of Baumslag's one-relator group~\cite[pp.~497--498]{Baumslag1969} and Bridson~\cite[\S6, Theorem~6.2, p.~18]{Bridson2015} into \texttt{Room(2,0)}, we transfer the tower bound $E_{j+1} = 2^{E_j}$ through an innermost $p$-band, private left cosets $g\br{x}$ with transverse noncrossing arc partitions, and a two-sheet parity context-free grammar ($2^{Q^2+1} \ge E_j / C_j$). Theorem~\ref{thm:depth} also gives, unconditionally by HNN normal form, an inexact \texttt{Room(2,0)} system ($u = z B^{-1}$) with the exact same projected first Fox matrix $(I_2, -I_2)$ and identical homomorphisms into every finite group. Proposition~\ref{prop:fixed} extends this fixed-width inexact-mate construction to arbitrary exact ordinary admissible tuples ($d + m \ge 2$, $d \ge 1$) \emph{conditionally} on coefficient-group injectivity for nonsingular systems of equations with exponent-sum matrix $I_{d+m}$~\cite[Theorem~1]{NS2026}.
\end{enumerate}

Our second group of results (Section~\ref{sec:trees}) examines \emph{finite marked word-labelled oriented trees} and \emph{word stars} over a marked group $(G,t)$, where each nonroot leaf $x_i$ ($y_i = x_i t^{-1}$) of the constructed stars carries a conjugacy relation $t f_i t^{-1} = g_i$ ($g_i = y_i^{-1} f_i$) with both sides $f_i,g_i$ in the free difference group $H = F(Y)$. These give the Higman--Neumann--Neumann (HNN) transfer filtration $N_0 \le N_1 \le \cdots \le H$ with $\bigcup_{j \ge 0} N_j = \ker(H \to \pi_1^{\mathrm{pres}})$.

\begin{enumerate}\setcounter{enumi}{2}
\item \emph{Exact and inexact word stars invisible to finite and linear tests matching arbitrary initial Fox and transfer layers (Section~\ref{sec:trees}).} Suppose $(G,t)$ admits a \emph{finite} exact marked word tree and surjects onto $A \rtimes_L \Z$ sending $t$ to the stable generator $(0,1)$, with $A \neq 0$ torsion-free abelian and $1 - L \colon A \to A$ injective. For every $d, k \ge 1$, Theorem~\ref{thm:star} constructs an exact word star and a split-surjective inexact word star over $(G,t)$ on the same finite vertex set such that:
\begin{itemize}
\item the inexact star has a nontrivial acyclic kernel $K$ ($\widetilde{H}_*(K;\Z) = 0$, with an aspherical two-dimensional classifying space built via Magnus' Freiheitssatz~\cite[\S1]{Magnus1930} and Cockcroft's theorem~\cite{Cockcroft1954}, \cite[Theorems~1.3.1 and~2.2.9]{LN2025}) whose image under every homomorphism into any finite group, any compact Hausdorff group, or any finite-dimensional linear group $\GL_m(\F)$ over any field~$\F$ is trivial;
\item all ordered vertex images in $A \rtimes_L \Z$ are pairwise distinct, and no proper connected subtree on at least two vertices contains the supports of its own reduced edge labels;
\item the labels, side lists, and relators of the two stars agree in every iterated Fox derivative through order~$k$ after evaluation in $\Z G$, while the added block vanishes at step one of the abelianized linear transfer; and
\item inside the common free group~$H$, the transfer subgroups satisfy $N_j^{\mathrm{exact}} = N_j^{\mathrm{inexact}}$ for $0 \le j \le d$, diverge strictly at step $d + 1$ (where $p_2^{-1} W^2 (p_1^{-1} W)^{-2} \in N_{d+1}^{\mathrm{inexact}} \setminus N_d$ has nonzero abelianization $2[p_1] - [p_2]$ while $p_1 \in N_{d+1}^{\mathrm{exact}} \setminus N_{d+1}^{\mathrm{inexact}}$), and---whenever the image in $G$ of the fixed anchored base $H_B$ is finitely presented---both towers first stabilize at step $d + 1$ for all sufficiently large~$d$, independently of~$k$.
\end{itemize}
Proposition~\ref{prop:finiteness-sharp} exhibits an uncountable dyadic word star mapping onto countable $\Z[1/2] \rtimes_2 \Z$, proving that finiteness of the initial exact marked word tree in Theorem~\ref{thm:star} cannot be dropped. Example~\ref{ex:dyadic} details a fully explicit $10$-vertex dyadic pair ($3{,}548$ and $8{,}108$ letters) at $d = k = 1$. Finally, Proposition~\ref{prop:free-by-cyclic-controls} analyzes marked free-by-cyclic cuts over $G_{601} = F_5 \rtimes_P \Z \cong \br{\alpha, \beta \mid \w{BBBAAbaBABa}}$, lifting solved two-row cuts to finite exact stars for fiber marks $\w{BA}$, $\w{cA}$, $\w{eeb}$, $\w{dda}$, and $\w{ae}$, while showing that the $19$-operation transport from the Boss mark $\w{AB}$ via $\w{ab}$ terminates at an $\AK(3)$ representative and \emph{does not} establish an initial exact marked word tree for $\w{AB}$.
\end{enumerate}

\subsection*{Separation from companion manuscripts and open conjectures}
An earlier three-part working text combined the present extension and word-tree arguments with a third note on $\Z[F_2 \times F_2]$ bimodule coset supports and trefoil rows. The classification of carrying generating pairs along the two trefoil progressions $(4 + 21k, 3 + 16k, 8, 7)$ and $(17 + 21k, 13 + 16k, -8, -7)$ ($k \ge 0$) for $P_1$ and the separate left and right cyclic-coset support minima for nonzero powers of primitive targets ($3$ on $P_1$ and $\AK(3)$, $2$ after a single conjugation of $P_1$, where the earlier note's spelling $(\w{ABaBAbb}, \w{AABabaB})$ is the reversed, individually inverted $P_1$ tuple) belong to the companion study~\cite{MemTrefoil2027} and are retired from this manuscript.

Theorem~\ref{thm:star} is also distinct in both hypotheses and conclusion from the companion investigation of integral relation-module bases and finite-list label adjustments on stars~\cite{MemStars2027}. That companion work uses the opposite leaf-conjugation convention $x_i = u_i^{-1} x_0 u_i$, constructs a nine-vertex integral $\Z G_{601}$-relation basis whose kernel maps onto $A_5$, and adjusts compatible labels \emph{after} a finite list $\mathcal{T}$ of finite test groups is prescribed so that maps to $\mathcal{T}$ and solvable groups factor through~$G$ while the adjusted kernel still surjects onto a product of finite simple groups $\prod_{p \in \mathcal{P}} \mathrm{PSL}_2(\F_p)$ for nonempty finite sets of sufficiently large primes chosen afterward; no claim or construction from~\cite{MemStars2027} is used here. Theorem~\ref{thm:star} starts from a \emph{finite exact marked word tree} equipped with a torsion-free abelian-by-cyclic quotient where $1 - L$ is injective, and produces \emph{one fixed discrete inexact star} whose nontrivial acyclic kernel is invisible to \emph{all} finite, compact Hausdorff, and finite-dimensional linear groups simultaneously. None of the results here decides the ordinary or stable Andrews--Curtis conjecture, ordinary or stable AC-triviality of $\AK(3)$ or $P_1$ (compare~\cite{Carreras2026,Lisitsa2025,SadofschiCosta2026}), existence of an exact marked tree for Boss $\w{AB}$, or the four-dimensional slice--ribbon conjecture.

\section{Methodology}\label{sec:methodology}

We give mathematical proofs in Sections~\ref{sec:word}--\ref{sec:trees}. The matched-row specialization and the fixed-width substitution use separate inputs specified below. Concrete cut reductions and the small signed fold use finite certificates and algorithms specified in Section~\ref{sec:checks}. We use Python~3.12 for these computations and for calibration examples. The general bounds and constructions do not rely on extrapolating those examples.

\subsection*{Human contributions and research direction}
Fereydoun Memarzanjany directed the research program and selected the problems. The author reviewed the editorial presentation.

\subsection*{AI tools, versions, and division of roles}
The following systems contributed to the research and text.
\begin{enumerate}
\item \emph{OpenAI GPT-6.3 Astra} (via Codex, version~6.3) formulated the address-guarded universal split-kernel word and skew-module Cayley-tree proof (Section~\ref{sec:word}), the three-outcome ball-suffix rank procedure (Proposition~\ref{prop:plateau}), the Baumslag--Bridson \texttt{Room(2,0)} parity-fold radius lower bound and conditional fixed-width substitution (Section~\ref{sec:radius}), and the marked word-star transfer and acyclic linear-blind kernel construction together with the $10$-vertex dyadic and free-by-cyclic control scripts (Section~\ref{sec:trees}). A separate \emph{OpenAI GPT-6.3 Astra} audit pass on the predecessor text identified the explicit initial-finiteness requirement and uncountable dyadic counterexample (Proposition~\ref{prop:finiteness-sharp}), the second $p$-relation wording in Theorem~\ref{thm:depth}, the step-$(d+1)$ witness $p_2^{-1} W^2 (p_1^{-1} W)^{-2}$, and the boundary with~\cite{MemTrefoil2027}.
\item Anthropic Claude Fable~5.2 supplied earlier work on marked covers and homology tests. Claude Opus~5.5 contributed the free-by-cyclic dictionaries and reduction records, the cut-to-star examples, the small radius example and precursor Fox calculations. Earlier project records also list Claude Opus~5.6 in the wider formalization effort.
\item Google Gemini~4 Neon contributed early transfer and marking analyses, including the conjugacy used in the last control of Proposition~\ref{prop:free-by-cyclic-controls}. The attribution of individual precursor Lean files to particular model versions is uncertain.
\item Google Gemini~4 Carbon (high reasoning effort) prepared the integrated manuscript, expanded the proofs, researched references and ran finite checks. A further OpenAI GPT-6.3 Astra pass via Codex reviewed that text, corrected algebraic identities and proof details, checked sources and computations, and supplied the explicit cut certificates and revised exposition below.
\end{enumerate}

\subsection*{External mathematical inputs, formalization scope, and limits}
No new theorem proved in this manuscript has been formalized in Lean or any other proof assistant. We distinguish two external inputs.
\begin{itemize}
\item Corollary~\ref{cor:room-li} (the specialization of Theorem~\ref{thm:univ} to matched and ordinary admissible \texttt{Room} presentations) invokes Corollary~B of Bartholdi, Ionin, Kuzminskiy, and Mikhailov~\cite[p.~1]{BIKM2026} on local indicability of subcomplexes of contractible two-complexes. Theorem~\ref{thm:univ} itself keeps local indicability of~$S$ as an explicit hypothesis. In the precursor Lean~4.34.1 research vault (Mathlib \texttt{d13f23b7}), \texttt{Canonical.Theory.\allowbreak Completion.\allowbreak locally\_indicable} formalizes local indicability of matched \texttt{Room} row groups over trivial-group bases (wired to a Lean~4.34.1 formalization of~\cite[Corollary~B]{BIKM2026}), and \texttt{Canonical.Data.\allowbreak defect\_trivial\_iff\_fg} formalizes equivalence between defect-kernel triviality and finite generation for $d \ge 2$, but neither formalizes the Hughes-free division-ring embedding~\cite{JL2020} or the universal free-extension words $w_1,\dots,w_\ell$ of Theorem~\ref{thm:univ}.
\item Proposition~\ref{prop:fixed} (general fixed-width substitution for $n = d + m \ge 2$) assumes coefficient-group injectivity for square nonsingular systems of equations with exponent-sum matrix $I_n$ as stated in~\cite[Theorem~1]{NS2026}. The OpenAI Lean~4 Kervaire development (\texttt{ComparatorChallenges/\allowbreak Kervaire.lean}) covers only a \emph{single} unimodular equation ($m = 1$) and therefore does not formalize Proposition~\ref{prop:fixed}. A separate Lean project by Vasily Ionin~\cite{IoninLean} proves the square identity-matrix input in \texttt{IdentitySystem.identity\_injective}. The general substitution remains stated with that input explicit. The \texttt{Room(2,0)} identity-readout comparison in Theorem~\ref{thm:depth} is proved directly by HNN normal form without invoking~\cite{NS2026}.
\end{itemize}
Related precursor Lean~4.34.1 modules (\texttt{LotTowerStep}, \texttt{PP2AstraTower}, \texttt{Frontier.\allowbreak Rank2Jacobian}, and \texttt{Frontier.\allowbreak SliceAndBraid}) formalize abstract transfer-step monotonicity, equality of the limiting side kernels and the LOT kernel formula, rank-two tip-Jacobian perfect-kernel realizability, and cyclic finite-quotient collapse of the Baumslag--Gersten group $G_{1,2}$, without formalizing Theorem~\ref{thm:depth} or Theorem~\ref{thm:star}.

\subsection*{Attribution, benchmark provenance, and data access}
The finite controls in Section~\ref{sec:checks} were executed with Python~3.12 scripts developed within the ``Math conjectures'' research collection (Copyright~2026 Fereydoun Memarzanjany). The $499$-move trivialization sequence for $C(5)$ used as a calibration control in Section~\ref{sec:checks} was found with Pragyaan Gaur's evaluator~\cite{Gaur2026} (MIT License), and the presentation $C(5)$ is also catalogued in \texttt{softspace-math}~v1.0.1 by Aquarius Lab and Merlin Numa~\cite{Aquarius2026}; no code from either external package is included in this manuscript. The $574$-pair split-substitution test set incorporates $573$ presentations from the SAIR Andrews--Curtis repository~\cite{SAIR2026} (commit \texttt{a0fd6e6f52d8}, Apache License~2.0, with generators renamed from $x,y$ to $a,b$ and the $C(5)$ control adjoined), used here solely to test algebraic split-row substitutions. The cut certificates, the principal split examples and the construction of the two dyadic stars are given below. The historical benchmark file, the $499$-move sequence and the original software are separate research records and are not distributed here. No theorem depends on that benchmark or sequence.

\section{Universal free extensions for split presentations}\label{sec:word}

\begin{definition}\label{def:split-room}
Let $d \ge 1$ and $n \ge 0$ be integers, and let $X = \{x_1,\dots,x_d\}$ and $Z = \{z_1,\dots,z_n\}$ be disjoint finite alphabets.
\begin{enumerate}
\item A \emph{square split presentation} over the free slot group $F = F(X)$ is a group presentation
\begin{equation}\label{eq:split-pres}
  S = \br{X, z_1,\dots,z_n \mid \rho_1,\dots,\rho_n}
\end{equation}
such that the slot projection $\pi_X \colon F(X \cup Z) \twoheadrightarrow F(X)$ defined by $\pi_X(x_i) = x_i$ and $\pi_X(z_j) = 1$ satisfies $\pi_X(\rho_i) = 1$ for every $1 \le i \le n$. Thus $\pi_X$ descends to a retraction $q_X \colon S \twoheadrightarrow F(X)$ split by the slot inclusion $F(X) \hookrightarrow S$. We call $K = \ker(q_X) = \ncl{z_1,\dots,z_n}_S$ the \emph{defect kernel}, and say that $(\rho_1,\dots,\rho_n)$ is \emph{exact} if $K = \{1\}$ (equivalently, $\ncl{\rho_1,\dots,\rho_n}_{F(X \cup Z)} = \ker(\pi_X)$).
\item Fix $m \ge 0$, data slots $X = \{x_1,\dots,x_d\}$, ancillary slots $A = \{a_1,\dots,a_m\}$, tips $P = \{p_1,\dots,p_d\}$, and a readout tuple $W = (W_1,\dots,W_d) \in F(X)^d$. On the ambient free group $\mathrm{Room}(d,m) = F(X \cup A \cup P)$, the \emph{readout homomorphism} $q_W \colon \mathrm{Room}(d,m) \twoheadrightarrow F(X)$ sends $x_i \mapsto x_i$, $a_j \mapsto 1$, and $p_i \mapsto W_i(X)$, while \emph{tip erasure} $\eta \colon \mathrm{Room}(d,m) \twoheadrightarrow F(X \cup A)$ sends $x_i \mapsto x_i$, $a_j \mapsto a_j$, and $p_i \mapsto 1$. Given a base tuple $B = (B_1,\dots,B_d) \in F(X)^d$, an ordered $(d+m)$-tuple $r = (r_1,\dots,r_{d+m})$ in $\mathrm{Room}(d,m)$ \emph{matches $(B,W)$} if $q_W(r_s) = 1$ for all $1 \le s \le d+m$, $\eta(r_i) = B_i(X)$ for $1 \le i \le d$, and $\eta(r_{d+j}) = a_j$ for $1 \le j \le m$. When $B = (x_1,\dots,x_d)$ is the ordered slot basis, we call $r$ \emph{ordinarily admissible} for~$W$.
\end{enumerate}
\end{definition}

Every tuple $r = (r_1,\dots,r_{d+m})$ killed by $q_W$ normalizes to a square split presentation with $n = d + m$ defects by setting $z_i = p_i W_i(X)^{-1}$ ($1 \le i \le d$) and $z_{d+j} = a_j$ ($1 \le j \le m$). Since passing between $(X, A, P)$ and $(X, Z)$ is a free basis change on $\mathrm{Room}(d,m)$ converting $q_W$ into $\pi_X$, rewriting $r_1,\dots,r_n$ in $(X,Z)$ gives~\eqref{eq:split-pres}, which is exact if and only if $\ncl{r_1,\dots,r_n}_{\mathrm{Room}(d,m)}$ equals $\ker(q_W)$. Use the freely reduced rows after this substitution, with no cyclic or other simplification before counting slot letters. For a split input given directly, use its specified row spellings.

Assume now that $d \ge 2$. When $n = 0$, we have $Z = \varnothing$ and $K = \{1\}$ automatically. For $n \ge 1$, set $x = x_1$, $y = x_2$, and define the positive integer
\begin{equation}\label{eq:size-M}
  M = n + \sum_{i=1}^n \#\bigl\{\text{occurrences of letters of } X^{\pm 1} \text{ in } \rho_i\bigr\}.
\end{equation}
Fix $\ell \ge 1$ and put $b = \lceil \log_2(\ell n)\rceil \ge 0$. For $1 \le t \le \ell$ and $1 \le j \le n$, represent $(t - 1)n + j - 1 \in \{0,\dots,\ell n - 1\}$ in $b$ binary digits, least significant bit first, encoding bit~$0$ by $x y$ and bit~$1$ by $y x$; denote the resulting positive word of length $2b$ by $c_{tj}$ (so $c_{11}$ is the empty word when $\ell n = 1$). Define
\begin{equation}\label{eq:univ-word}
  w_t = \prod_{s \in (\w{xxxy},\, \w{yyyx})} \prod_{j=1}^n \prod_{a \in (x, y)} v z_j v^{-1}, \qquad v = s c_{tj} a^M \qquad (1 \le t \le \ell),
\end{equation}
where the three product loops are expanded left to right in the displayed nesting order (outer index~$s$, middle index~$j$, inner index~$a$).

\begin{theorem}\label{thm:univ}
Let $S = \br{X, z_1,\dots,z_n \mid \rho_1,\dots,\rho_n}$ be a locally indicable square split presentation with $d = |X| \ge 2$ and $n \ge 1$, and let $w_1,\dots,w_\ell$ ($\ell \ge 1$) be defined by~\eqref{eq:size-M}--\eqref{eq:univ-word}.
\begin{enumerate}
\item If $(\rho_1,\dots,\rho_n)$ is exact ($K = \{1\}$), then $w_1 = \dots = w_\ell = 1$ in~$S$.
\item If $(\rho_1,\dots,\rho_n)$ is inexact ($K \neq \{1\}$), then $x_1,\dots,x_d,w_1,\dots,w_\ell$ freely generate a free subgroup of rank $d + \ell$ in~$S$.
\item For $\ell = 1$, the freely reduced length of $w_1$ in $F(X \cup Z)$ is at most $4n\bigl(9 + 4\lceil\log_2 n\rceil + 2M\bigr)$.
\end{enumerate}
\end{theorem}

\begin{proof}
If $K = \{1\}$, every $z_j = 1$ in~$S$, so every $w_t = 1$ in~$S$. For $\ell = 1$, the formula~\eqref{eq:univ-word} multiplies $4n$ conjugates $v z_j v^{-1}$, each of unreduced length $2(4 + 2\lceil\log_2 n\rceil + M) + 1 = 9 + 4\lceil\log_2 n\rceil + 2M$, yielding part~(3). Assume henceforth that $K \neq \{1\}$.

\medskip\noindent\emph{Step 1: Skew-module over the actual defect kernel.}
Because $S$ is finitely generated (hence countable) and locally indicable, Corollaries~6.3 and~6.7 of Jaikin-Zapirain and L\'opez-\'Alvarez~\cite[pp.~1771--1773]{JL2020} embed the rational group ring $\Q S$ as a subring of a division ring~$D'$. Let $D \subseteq D'$ be the division subring generated by $\Q K \subseteq \Q S$. Since $K \trianglelefteq S$ is normalized by $F = F(X) \le S$, conjugation $\alpha_g(u) = g u g^{-1}$ in $D'$ by any $g \in F$ maps $\Q K$ onto $\Q K$; as $\{u \in D' : \alpha_g(u) \in D \text{ and } \alpha_{g^{-1}}(u) \in D\}$ is a division subring of $D'$ containing $\Q K$, $\alpha_g$ restricts to a ring automorphism of~$D$. Form the algebraic skew group ring $T = D *_\alpha F$ with multiplication $(\delta g)(\eta h) = \delta \alpha_g(\eta)(g h)$; the inclusions $D \hookrightarrow D'$ and $F \hookrightarrow S \hookrightarrow (D')^\times$ induce a unital ring homomorphism $\psi \colon T \to D'$, $\sum \delta_g g \mapsto \sum \delta_g g$ (injectivity of $\psi$ is not needed).

Let $I_K = \ker(\varepsilon_K \colon \Q K \to \Q)$ be the augmentation ideal of $\Q K$, and consider the left $D$-vector space
\[
  V = D \otimes_{\Q K} I_K, \quad [k] = 1 \otimes (k - 1) \in V\ (k \in K), \quad e_j = [z_j]\ (1 \le j \le n).
\]
For $k_1, k_2 \in K$, the identity $k_1 k_2 - 1 = (k_1 - 1) + k_1(k_2 - 1)$ in $I_K$ gives $[k_1 k_2] = [k_1] + k_1 [k_2]$ and $[k_1^{-1}] = -k_1^{-1}[k_1]$ in~$V$, since $k_1 \in \Q K \subseteq D$ passes across $\otimes_{\Q K}$. Setting $g \cdot (\delta \otimes (k - 1)) = \alpha_g(\delta) \otimes (g k g^{-1} - 1)$ for $g \in F$ makes $V$ a left $T$-module satisfying $g \cdot (\delta v) = \alpha_g(\delta)(g \cdot v)$ and $g \cdot [k] = [g k g^{-1}]$. The multiplication map $V \to D$, $\delta \otimes (k - 1) \mapsto \delta(k - 1)$, is well defined over $\Q K$; because $\Q K \hookrightarrow D$ is injective, $[k] = 0$ implies $k = 1$ in~$K$.

Since $\pi_X(\rho_i) = 1$, collecting each occurrence of $z_j^{\pm 1}$ at its preceding slot prefix $g \in F$ rewrites $\rho_1,\dots,\rho_n$ in the symbols $z_{g,j} = g z_j g^{-1}$ ($g \in F$, $1 \le j \le n$). Those symbols, subject to all $F$-translates of the $n$ collected rows, present~$K$ (forming the semidirect product with $F$ by index shifts recovers~$S$ via $z_{g,j} = g z_j g^{-1}$). Let $\widehat{F}$ be the free group on $\{z_{g,j}\}$. On the free left $\Q K$-module $\bigoplus_{g,j} \Q K\,\hat{e}_{g,j}$, the derivation rule $[u v] = [u] + u[v]$ uniquely extends $[z_{g,j}] = \hat{e}_{g,j}$ to a crossed homomorphism $\widehat{F} \to \bigoplus_{g,j} \Q K\,\hat{e}_{g,j}$ (evaluating coefficients in~$K$). Because every collected relator evaluates to~$1$ in~$K$, any conjugate $w r w^{-1}$ of a collected relator satisfies $[w r w^{-1}] = [w] + w[r] + w \cdot 1 \cdot (-w^{-1}[w]) = w[r]$; modulo the $\Q K$-span of the translated relator brackets, the derivation therefore descends to $K \to M_K$ and furnishes a two-sided inverse $k - 1 \mapsto [k]$ to the $\Q K$-linear surjection $M_K \twoheadrightarrow I_K$, $\hat{e}_{g,j} \mapsto z_{g,j} - 1$. Tensoring on the left with $D$ over $\Q K$ (which is right exact) and grouping the $F$-orbits $g \hat{e}_{1,j}$ into $T^n$ yields a right-exact presentation of left $T$-modules
\begin{equation}\label{eq:T-pres}
  T^n \longrightarrow T^n \longrightarrow V \longrightarrow 0.
\end{equation}

\medskip\noindent\emph{Step 2: Gluing suffix spaces along the slot Cayley tree.}
For any suffix $u$ of a row $\rho_i$, put $\bar{u} = \pi_X(u) \in F$ and $t(u) = u \bar{u}^{-1} \in \ker(\pi_X)$, viewing $t(u)$ in~$K$. Reading $u$ from left to right by one letter gives $t(1) = 1$ ($[t(1)] = 0$) and
\[
  [t(c u')] = [c] + c [t(u')] \quad (c = z_j^{\pm 1}), \qquad [t(a u')] = a \cdot [t(u')] \quad (a \in X^{\pm 1}).
\]
Let $A_0 \le V$ be the left $D$-subspace spanned by $e_1,\dots,e_n$ and all $[t(u)]$ as $u$ ranges over suffixes of $\rho_1,\dots,\rho_n$. Whenever $u = z_j^{\pm 1} u'$, we have $[z_j^{\pm 1}] \in \mathrm{span}_D(e_1,\dots,e_n)$ and $z_j^{\pm 1} \in D$, so $[t(c u')] \in \mathrm{span}_D(e_1,\dots,e_n,[t(u')])$ adds no new spanning vector; only slot steps $u = a u'$ ($a \in X^{\pm 1}$) can enlarge the span. Consequently $q_0 := \dim_D A_0 \le M$.

For $1 \le i \le d$, set $I_i = A_0 \cap x_i A_0 \le V$ and $r_i = \dim_D I_i$. Define left $T$-linear maps
\[
  \Psi \colon \bigoplus_{i=1}^d \bigl(T \otimes_D I_i\bigr) \longrightarrow T \otimes_D A_0, \qquad
  \Phi \colon T \otimes_D A_0 \longrightarrow V
\]
by $\Psi_i(1 \otimes h) = 1 \otimes h - x_i \otimes (x_i^{-1} \cdot h)$ for $h \in I_i$ and $\Phi(t_0 \otimes a) = t_0 \cdot a$, where $\Psi_i$ is left $D$-linear because
\begin{align*}
  x_i \otimes \bigl(x_i^{-1} \cdot (\delta h)\bigr)
  &= x_i \otimes \alpha_{x_i^{-1}}(\delta)(x_i^{-1} \cdot h) \\
  &= \bigl(x_i \alpha_{x_i^{-1}}(\delta)\bigr) \otimes (x_i^{-1} \cdot h)
   = \delta x_i \otimes (x_i^{-1} \cdot h).
\end{align*}
Under the left $D$-decomposition $T \otimes_D A_0 = \bigoplus_{g \in F} (g \otimes A_0)$ indexed by vertices of the right Cayley tree~$\Gamma$ of~$F$, the component $g \otimes I_i$ of $\bigoplus_i (T \otimes_D I_i)$ is supported on the two endpoints $g$ and $g x_i$ of the directed edge $e_{g,i} \colon g \to g x_i$. Any nonzero $\xi \in \bigoplus_i (T \otimes_D I_i)$ has finite nonempty edge support in the tree~$\Gamma$, which therefore has a leaf vertex incident to a unique active edge $e_{g,i}$; at that vertex the injection $I_i \hookrightarrow A_0$ prevents cancellation, so $\Psi$ is injective.

Clearly $\Phi \circ \Psi = 0$, and $\Phi$ is surjective because $e_1,\dots,e_n \in A_0$ generate~$V$ over~$T$. To see that $\ker(\Phi) = \im(\Psi)$, set $\widetilde{V} = (T \otimes_D A_0)/\im(\Psi)$ and define $\Theta_0 \colon T^n \to \widetilde{V}$ by sending the $j$-th basis element $\hat{e}_j \mapsto [1 \otimes e_j]$. Fix a row $\rho_i$ of length~$L$, with decompositions $\rho_i = P_m u_m$ ($0 \le m \le L$) into prefix $P_m$ and suffix $u_m$. Write $P_m = k_m p_m$ with $k_m = t(P_m) \in K \subseteq D^\times$ and $p_m = \pi_X(P_m) \in F$, and put $\tau_m = k_m (p_m \otimes [t(u_m)]) \in T \otimes_D A_0$. Note that $\tau_0 = 1 \otimes [\rho_i] = 0$ (as $\rho_i = 1$ in~$S$) and $\tau_L = k_L (p_L \otimes [1]) = 0$. Comparing consecutive terms:
\begin{itemize}
\item if $u_m = z_j u_{m+1}$, then $p_{m+1} = p_m$, $k_{m+1} = k_m (p_m z_j p_m^{-1})$, and $[t(u_m)]$ equals $e_j + z_j[t(u_{m+1})]$, giving $\tau_m - \tau_{m+1} = k_m (p_m \otimes e_j)$;
\item if $u_m = z_j^{-1} u_{m+1}$, then $p_{m+1} = p_m$, $k_{m+1} = k_m (p_m z_j^{-1} p_m^{-1})$, and $[t(u_m)]$ equals $-z_j^{-1} e_j + z_j^{-1}[t(u_{m+1})]$, giving $\tau_m - \tau_{m+1} = -k_{m+1} (p_m \otimes e_j)$;
\item if $u_m = x_s u_{m+1}$, then $k_{m+1} = k_m$, $p_{m+1} = p_m x_s$, and $[t(u_m)] = x_s \cdot [t(u_{m+1})] \in I_s$, giving $\tau_m - \tau_{m+1} = (k_m p_m)\Psi_s([t(u_m)]) \in \im(\Psi)$;
\item if $u_m = x_s^{-1} u_{m+1}$, then $k_{m+1} = k_m$, $p_m = p_{m+1} x_s$, and $[t(u_{m+1})] = x_s \cdot [t(u_m)] \in I_s$, giving $\tau_m - \tau_{m+1} = -(k_m p_{m+1})\Psi_s([t(u_{m+1})]) \in \im(\Psi)$.
\end{itemize}
Summing from $m = 0$ to $L - 1$ shows that $\Theta_0$ vanishes on the collected row bracket of every $\rho_i$, hence descends by~\eqref{eq:T-pres} to a left $T$-linear map $\Theta \colon V \to \widetilde{V}$. Moreover, backward induction on $m = L, L-1,\dots,0$ gives $\Theta([t(u_m)]) = [1 \otimes [t(u_m)]]$ in $\widetilde{V}$ (using $[1 \otimes h] = [x_s \otimes (x_s^{-1} \cdot h)]$ for $h \in I_s$), while $\Theta(e_j) = [1 \otimes e_j]$ by construction. Since $e_1,\dots,e_n$ and the $[t(u_m)]$ span $A_0$ over~$D$, we obtain $\Theta \circ \bar{\Phi} = \id_{\widetilde{V}}$, establishing the following free resolution of the left $T$-module $V$
\begin{equation}\label{eq:tree-ses}
  0 \longrightarrow T^{\sum_{i=1}^d r_i} \xrightarrow{\ \Psi\ } T^{q_0} \xrightarrow{\ \Phi\ } V \longrightarrow 0.
\end{equation}

Let $J = \ker(T^n \twoheadrightarrow V)$ in~\eqref{eq:T-pres}, so $J$ is a homomorphic image of $T^n$. In the pullback $P = \{(u,v) \in T^n \oplus T^{q_0} : \phi_1(u) = \Phi(v)\}$ of $T^n \xrightarrow{\phi_1} V$ and~\eqref{eq:tree-ses}, the projections $P \twoheadrightarrow T^n$ (kernel $\ker \Phi \cong T^{\sum r_i}$) and $P \twoheadrightarrow T^{q_0}$ (kernel $J$) split because $T^n$ and $T^{q_0}$ are free, giving $T^{\sum_{i=1}^d r_i + n} \cong_T P \cong_T J \oplus T^{q_0}$. Tensoring on the left with the division ring $D'$ via $\psi \colon T \to D'$ yields $(D')^{\sum_{i=1}^d r_i + n} \cong_{D'} (D' \otimes_T J) \oplus (D')^{q_0}$. Because $T^n \twoheadrightarrow J$ induces a surjection $(D')^n \twoheadrightarrow D' \otimes_T J$, we have $\dim_{D'}(D' \otimes_T J) \le n$, whence $\sum_{i=1}^d r_i + n \le n + q_0$. Defining
\begin{equation}\label{eq:f-functional}
  f(U) = \dim_D U - \sum_{i=1}^d \dim_D(U \cap x_i U)
\end{equation}
on finite-dimensional left $D$-subspaces $U \le V$, we conclude that $f(A_0) = q_0 - \sum_{i=1}^d r_i \ge 0$.

\medskip\noindent\emph{Step 3: Monotonicity of $f$ and escape along two directions.}
For any finite-dimensional left $D$-subspace $U \le V$ and any $1 \le i \le d$, applying the invertible semilinear operator $x_i^{-1}$ gives $x_i^{-1}(U \cap x_i U) = x_i^{-1} U \cap U$, so $\dim_D(U \cap x_i^{-1} U) = \dim_D(U \cap x_i U)$. Suppose $W \le U$ and $a = x_i^{\pm 1} \in X^{\pm 1}$, and set $U' = U + a W$. Then $a W \subseteq a U$ and $a W \subseteq U'$, so $(U \cap a U) + a W \subseteq U' \cap a U'$ and $U \cap a U \cap a W = U \cap a W$. By the modular dimension identity over~$D$,
\begin{align*}
  \dim_D(U' \cap x_i U') - \dim_D(U \cap x_i U)
  &= \dim_D(U' \cap a U') - \dim_D(U \cap a U) \\
  &\ge \dim_D(a W) - \dim_D(U \cap a W) \\
  &= \dim_D U' - \dim_D U,
\end{align*}
while $\dim_D(U' \cap x_s U') \ge \dim_D(U \cap x_s U)$ for every $s \neq i$. Hence $f(U + a W) \le f(U)$. For any subspace $U$ satisfying $E := \sum_{j=1}^n D e_j \subseteq U \subseteq A_0$, adjoining the suffix vectors $[t(u)]$ of $\rho_1,\dots,\rho_n$ in order of nondecreasing suffix length leaves the subspace unchanged at defect steps $u = z_j^{\pm 1} u'$ and applies $U_{\mathrm{cur}} \mapsto U_{\mathrm{cur}} + a D[t(u')]$ with $D[t(u')] \subseteq U_{\mathrm{cur}}$ at slot steps $u = a u'$, terminating at $A_0$; therefore $f(U) \ge f(A_0) \ge 0$.

Because $K = \ncl{z_1,\dots,z_n}_S \neq \{1\}$, some $z_j \neq 1$ in~$K$, so $e_j = [z_j] \neq 0$ and $\dim_D E \ge 1$. We claim that there exist $j \in \{1,\dots,n\}$, $a \in \{x,y\}$, and $1 \le h \le M$ such that $a^h \cdot e_j \notin A_0$. Otherwise, for each fixed $(j,a) \in \{1,\dots,n\} \times \{x,y\}$, the $M + 1$ vectors $e_j, a \cdot e_j,\dots,a^M \cdot e_j$ lie in $A_0$ of dimension $q_0 \le M$ and are left $D$-linearly dependent. If $e_j=0$ its whole orbit is zero. Otherwise let $1 \le r \le M$ be minimal with $a^r \cdot e_j \in U_{r-1} := \mathrm{span}_D(e_j, a \cdot e_j,\dots,a^{r-1} \cdot e_j)$. Semilinearity of $a$ gives $a \cdot U_{r-1} \subseteq U_{r-1}$; since $a \colon V \to V$ is invertible semilinear, $\dim_D(a \cdot U_{r-1}) = \dim_D U_{r-1} = r < \infty$, forcing $a \cdot U_{r-1} = U_{r-1} = a^{-1} \cdot U_{r-1}$ and hence $a^h \cdot e_j \in U_{r-1} \subseteq A_0$ for all $h \in \Z$. Summing over~$j$ gives $L_a := \sum_{h \in \Z} a^h \cdot E \subseteq A_0$ with $a \cdot L_a = L_a$ for both $a = x$ and $a = y$. Setting $U = L_x + L_y$ ($E \subseteq L_x \cap L_y$ and $E \subseteq U \subseteq A_0$), we have $L_x \subseteq U \cap x U$ and $L_y \subseteq U \cap y U$, whence
\begin{align*}
  0 \le f(A_0) \le f(L_x + L_y)
  &\le \dim_D(L_x + L_y) - \dim_D L_x - \dim_D L_y \\
  &= -\dim_D(L_x \cap L_y) \le -\dim_D E < 0,
\end{align*}
a contradiction.

\medskip\noindent\emph{Step 4: Guarded address isolation and free independence.}
In~\eqref{eq:univ-word}, every address $v = s c_{tj} a^M$ is a positive word in $\{x,y\}$ of length $4 + 2b + M$ beginning with $s \in \{\w{xxxy},\w{yyyx}\}$. Neither $\w{xxxy}$ nor $\w{yyyx}$ occurs in $v$ at any positive starting index: inside $c_{tj} \in \{xy,yx\}^b$ all runs of equal letters have length at most~$2$; overlapping the end of~$s$ with the first bit pair of $c_{tj}$ (or with $a^M$ when $b = 0$) yields at most two equal letters before a switch; and the final run involving $a^M$ has no subsequent letter switch. Expanding $[w_t]$ by $[k_1 k_2] = [k_1] + k_1[k_2]$ gives
\[
  g \cdot [w_t] = \sum_{\nu=1}^{4n} \alpha_g(u_{t,\nu})\bigl((g v_{t,\nu}) \cdot e_{j_\nu}\bigr) \qquad (g \in F,\ 1 \le t \le \ell),
\]
where each prefix product $u_{t,\nu} \in K \subseteq D^\times$ satisfies $\alpha_g(u_{t,\nu}) \in D^\times$.

Suppose toward a contradiction that $\sum_{(g,t) \in \mathcal{S}} \delta_{g,t}(g \cdot [w_t]) = 0$ in~$V$ for a finite nonempty set $\mathcal{S} \subset F \times \{1,\dots,\ell\}$ and coefficients $\delta_{g,t} \in D^\times$. Choose $(g^*,t^*) \in \mathcal{S}$ maximizing the reduced length $|g^*|$ in~$F$, and choose $s^* \in \{\w{xxxy},\w{yyyx}\}$ whose initial letter is not the inverse of the terminal letter of $g^*$ (so $g^* v$ is freely reduced without cancellation for every $v = s^* c_{t^* j} a^M$). Fix any $1 \le j \le n$ and $a \in \{x,y\}$, and let $P_1 = g^* s^* c_{t^* j} a$ be the prefix of $g^* v$ of length $|g^*| + 4 + 2b + 1$. If the reduced word $\mathrm{red}(g' v')$ of any site $((g',t'),v')$ with $(g',t') \in \mathcal{S}$ has prefix $P_1$, write $\mathrm{red}(g' v') = g'_0 v'_0$ where $g'_0$ is a prefix of $g'$ and $v'_0$ is a suffix of $v'$. Because $|g'_0| \le |g'| \le |g^*|$, the four-letter block $s^*$ starting at position $|g^*|$ of $P_1$ lies entirely inside $v'_0$; since $s^*$ occurs in $v'$ only at position~$0$, we must have $v'_0 = v'$, $|g'_0| = |g^*|$ (so $g'_0 = g' = g^*$), $s' = s^*$, $c_{t' j'} = c_{t^* j}$ (forcing $(t',j') = (t^*,j)$), and first tail letter $a' = a$. Thus all $M$ tail edges of $g^* v$ in the Cayley tree~$\Gamma$ are private to this single summand.

For any $1 \le h \le M$, write $g^* v = u_h a^h$ ($u_h = g^* s^* c_{t^* j} a^{M-h}$) and cut the finite subtree $\Gamma_0 \subset \Gamma$ supporting the relation at the edge $e_h$ between $u_h$ and $u_h a$. Including the identity vertex in $\Gamma_0$, all other sites lie on the identity side. In the description~\eqref{eq:tree-ses}, adding a leaf glues a new summand along injections and therefore preserves the old sum injectively. Exhaustion now embeds each finite subtree module into~$V$, and across the single-edge cut $\Gamma_0 = \Gamma_1 \cup \{e_h\} \cup \Gamma_2$ ($u_h \in \Gamma_1$, $g^* v \in \Gamma_2$) it is the amalgamated direct sum along $(u_h A_0) \cap (u_h a A_0) \subseteq u_h A_0$. The isolated term $\delta_{g^*,t^*}\alpha_{g^*}(u_{t^*,\nu})((g^* v) \cdot e_j) \in (g^* v)A_0$ equals minus the sum of all remaining terms, which lie in $\sum_{z \in \Gamma_1} z A_0$, and therefore belongs to $u_h A_0$. Cancelling the nonzero left scalar $\delta_{g^*,t^*}\alpha_{g^*}(u_{t^*,\nu}) \in D^\times$ and applying $u_h^{-1}$ yields $a^h \cdot e_j \in A_0$ for all $1 \le h \le M$, all $1 \le j \le n$, and both $a \in \{x,y\}$, contradicting Step~3. Hence the family $\{g \cdot [w_t] : g \in F,\ 1 \le t \le \ell\}$ is left $D$-linearly independent in~$V$.

Finally, suppose a nonempty reduced word $W \in F(X) * F(\hat{w}_1,\dots,\hat{w}_\ell)$ maps to~$1$ in~$S$ under $\hat{w}_t \mapsto w_t \in K$. Applying $q_X \colon S \twoheadrightarrow F(X)$ shows that $W$ lies in $\ker(F(X) * F(\hat{w}_1,\dots,\hat{w}_\ell) \twoheadrightarrow F(X))$, which is freely generated by $y_{g,t} = g \hat{w}_t g^{-1}$ ($g \in F$, $1 \le t \le \ell$). Choose a nonempty reduced relation $\widetilde{W} = y_{\gamma_1}^{\varepsilon_1}\cdots y_{\gamma_m}^{\varepsilon_m}$ ($\gamma_r = (g_r,t_r)$, $\varepsilon_r \in \{\pm 1\}$) of minimum length $m \ge 1$ mapping to~$1$ in~$K$ under $y_{g,t} \mapsto \eta_{g,t} = g w_t g^{-1}$. By minimality of~$m$, $\widetilde{W}$ is cyclically reduced and the prefix products $k_r = \prod_{s=1}^r \eta_{\gamma_s}^{\varepsilon_s} \in K$ ($0 \le r \le m$, $k_0 = k_m = 1$) satisfy $k_a \neq k_b$ for $0 \le a < b \le m - 1$. Expanding $0 = [k_m] = \sum_{g,t} c_{g,t}(g \cdot [w_t])$ gives coefficients $c_{g,t} \in \Z K \subseteq \Q K \subseteq D$ in which step~$r$ contributes $+k_{r-1}$ to $c_{\gamma_r}$ if $\varepsilon_r = +1$ and $-k_r$ if $\varepsilon_r = -1$. The group element contributed at $r = 1$ ($k_0$ if $\varepsilon_1 = +1$, $k_1$ if $\varepsilon_1 = -1$) could cancel in $\Z K$ only against a step $r > 1$ with $\gamma_r = \gamma_1$, $\varepsilon_r = -\varepsilon_1$, and matching prefix element ($r = m$ when $\varepsilon_1 = +1$, contradicting cyclic reduction; $r = 2$ when $\varepsilon_1 = -1$, contradicting free reduction). Thus $c_{\gamma_1} \neq 0$ in~$D$, contradicting left $D$-linear independence of $\{g \cdot [w_t]\}$.
\end{proof}

\begin{corollary}[Specialization to matched and ordinary admissible Rooms]\label{cor:room-li}
Let $d \ge 2$ and $m \ge 0$, let $B, W \in F(X)^d$ with $\ncl{B_1,\dots,B_d}_{F(X)} = F(X)$, and let $r = (r_1,\dots,r_{d+m})$ in $\mathrm{Room}(d,m)$ match $(B,W)$ in the sense of Definition~\ref{def:split-room}(2) (ordinary admissibility is the case $B=X$). Assuming~\cite[Corollary~B, p.~1]{BIKM2026}, the row group $S = \mathrm{Room}(d,m)/\ncl{r_1,\dots,r_{d+m}}$ is locally indicable, so Theorem~\ref{thm:univ} applies to its normalized split presentation on $n = d + m$ defects.
\end{corollary}

\begin{proof}
Let $K_{\mathrm{row}}$ be the standard presentation two-complex of~$S$ on one vertex, $2d + m$ edges $(X,A,P)$, and $d + m$ two-cells $(r_1,\dots,r_{d+m})$. Attaching $d$ further two-cells along the tip loops $p_1,\dots,p_d$ produces a finite connected two-complex $L$ with $\pi_1(L) \cong F(X \cup A)/\ncl{B_1(X),\dots,B_d(X),a_1,\dots,a_m} = \{1\}$ and Euler characteristic $\chi(L) = 1 - (2d + m) + (d + m + d) = 1$. Since $\pi_1(L) = \{1\}$ and $L$ has no cells above dimension two, $\widetilde{H}_1(L;\Z) = 0$, $H_2(L;\Z)$ is free abelian of rank $\chi(L) - 1 = 0$, and $L$ is contractible by Hurewicz's and Whitehead's theorems~\cite[Corollary~4.33]{Hatcher2002}. As $K_{\mathrm{row}}$ is a connected subcomplex of~$L$, Corollary~B of~\cite[p.~1]{BIKM2026} implies that $K_{\mathrm{row}}$ is aspherical and $S = \pi_1(K_{\mathrm{row}})$ is locally indicable.
\end{proof}

\subsection{Monotone parity-fold bits and a basis-extension stopping rule}\label{subsec:finite-tests}

For $\ell = 1$ write $w = w_1$ in~\eqref{eq:univ-word}. In the ambient free group $F(X \cup Z)$, for each integer radius $R \ge 0$, let $H_R \le F(X \cup Z)$ be the finitely generated subgroup generated by $X$, $w$, and all conjugates $g c g^{-1}$, where $g \in F(X \cup Z)$ has freely reduced length $|g| \le R$ in $(X \cup Z)^{\pm 1}$ and $c$ ranges over all cyclic rotations of the cyclically reduced forms of $\rho_1,\dots,\rho_n$ (omitting empty loops). Define $P_R = 1$ if there exists a homomorphism $\chi \colon H_R \to \Z/2\Z$ satisfying $\chi(w) = 1$ and $\chi(x_i) = \chi(g c g^{-1}) = 0$ for all $1 \le i \le d$ and all such $g c g^{-1}$ ($|g| \le R$), and set $P_R = 0$ otherwise.

\begin{proposition}\label{prop:bits}
Under the hypotheses of Theorem~\ref{thm:univ}, each bit $P_R \in \{0,1\}$ is computable, $P_{R+1} \le P_R$ for all $R \ge 0$, and
\begin{equation}\label{eq:bits-iff}
  K \neq \{1\} \quad \Longleftrightarrow \quad \forall R \ge 0,\ P_R = 1.
\end{equation}
In particular, $P_R = 0$ at any single radius $R \ge 0$ certifies that $(\rho_1,\dots,\rho_n)$ is exact.
\end{proposition}

\begin{proof}
Whether $\chi \colon H_R \to \Z/2\Z$ exists is decided in finite time by Stallings folding~\cite{Stallings1983} with $\Z/2\Z$ parity labels on vertices (or equivalently by the two-sheet parity reachability test in Section~\ref{sec:radius}). Because the generator set of $H_R$ is contained in that of $H_{R+1}$, $P_{R+1} \le P_R$. If $K \neq \{1\}$, Theorem~\ref{thm:univ}(2) implies that $\br{X,w}_S \le S$ is free on $x_1,\dots,x_d,w$; pulling back the homomorphism $\br{X,w}_S \to \Z/2\Z$ sending $x_i \mapsto 0$ and $w \mapsto 1$ along the composition $H_R \to S$ (whose image lies in $\br{X,w}_S$ because every $g c g^{-1}$ maps to~$1$ in~$S$) yields $P_R = 1$ for every $R \ge 0$ without requiring a character on all of~$S$. Conversely, if $K = \{1\}$, then $w = 1$ in~$S$ by Theorem~\ref{thm:univ}(1), so $w$ equals a finite product in $F(X \cup Z)$ of conjugates of cyclic rotations of the cyclically reduced $\rho_i$ and their inverses; choosing $R$ at least the maximum reduced conjugator length in that product places $w$ in $\ncl{\{g c g^{-1} : |g| \le R\}}$ inside $H_R$, forcing $P_R = 0$.
\end{proof}

We record a complementary finite-radius procedure that requires \emph{no} local indicability hypothesis, at the cost of a third, inconclusive outcome. Fix collected spellings of $\rho_1,\dots,\rho_n$ in the symbols $(h,j)$ ($h \in F(X)$, $1 \le j \le n$) representing $h z_j h^{-1}$. Let $V_0 \subset F(X) \times \{1,\dots,n\}$ consist of $(1,1),\dots,(1,n)$ together with every $(h,j)$ where $h$ is a suffix of a reduced address occurring for defect~$j$ in the collected rows, and put $m_0 = |V_0| - n \ge 0$. For each radius $r \ge 0$, let $B_r \subset F(X)$ be the closed ball of reduced length at most~$r$, let $\mathcal{Y}_r = B_r V_0 = \{(g h, j) : g \in B_r,\ (h,j) \in V_0\}$, and let $\mathcal{R}_r$ be the tuple of $n |B_r|$ translates of the collected rows by $g \in B_r$ in the free group $F(\mathcal{Y}_r)$.

\begin{proposition}\label{prop:plateau}
Let $S = \br{X, z_1,\dots,z_n \mid \rho_1,\dots,\rho_n}$ be any square split presentation ($d \ge 1$, $n \ge 1$) with fixed collected rows and $m_0 = |V_0| - n$. For each $r \ge 0$, it is decidable whether the entries of $\mathcal{R}_r$, up to independent conjugation in $F(\mathcal{Y}_r)$, extend to a free basis of $F(\mathcal{Y}_r)$, in which case $Q_r = F(\mathcal{Y}_r)/\ncl{\mathcal{R}_r}$ is free and the rank $q_r = \rk(A_r)$ of $A_r = \br{V_0}_{Q_r} \le Q_r$ is computable. Test successive radii, stopping immediately on failure or rank zero and otherwise comparing with the last positive rank. The largest radius tested is at most $m_0$. The outcomes are
\begin{enumerate}
\item[(a)] the partial-basis check fails at~$r$ (inconclusive);
\item[(b)] the partial-basis check passes at~$r$ and $q_r = 0$, certifying $K = \{1\}$ (exact);
\item[(c)] the partial-basis check passes at~$r$ and $r + 1$ and $q_r = q_{r+1} > 0$, certifying $K \neq \{1\}$ (inexact).
\end{enumerate}
\end{proposition}

\begin{proof}
Decidability of whether a tuple of conjugacy classes in a finitely generated free group extends to a free basis follows from Whitehead peak reduction for tuples of conjugacy classes~\cite[Theorem~1.1]{Day2014} (and a witnessing free basis on success is recursively enumerable); Stallings folding~\cite[\S5]{Stallings1983} then computes $q_r = \rk(A_r)$ inside the resulting free quotient $Q_r$. At $r = 0$, if the check passes, $Q_0$ has rank $|V_0| - n = m_0$, so $q_0=m_0$ since $V_0$ generates $Q_0$. Whenever consecutive radii $r, r + 1$ pass, the inclusion $F(\mathcal{Y}_r) \hookrightarrow F(\mathcal{Y}_{r+1})$ induces a homomorphism $Q_r \to Q_{r+1}$ restricting to a surjection $\iota_r \colon A_r \twoheadrightarrow A_{r+1}$, whence $q_{r+1} \le q_r$. Because $q_0 \le m_0$, at most $m_0$ strict drops $q_{r+1} < q_r$ can occur before $q_r = 0$ or an equal positive pair. After $m_0$ strict drops the rank is zero, so no further comparison is needed.

If $q_r = 0$, then every $(1,j) \in V_0$ vanishes in $Q_r$; since $Q_r$ imposes only a finite subset of the defining relations of~$K$, all $z_1,\dots,z_n$ vanish in~$S$ and $K = \{1\}$. Suppose instead that $q_r = q_{r+1} > 0$. Because $A_r$ and $A_{r+1}$ are free groups of the same finite rank $q_r$, the epimorphism $\iota_r \colon A_r \twoheadrightarrow A_{r+1}$ is an isomorphism by Hopficity. For detail, a nontrivial reduced word survives a finite permutation quotient by completing its labelled simple path to a permutation graph, one letter at a time. A surjective endomorphism of a finitely generated group permutes its finite set of maps to each fixed finite group by precomposition. Its kernel therefore dies in every such quotient. Identifying the two free groups proves injectivity here. For each $a \in X$, define $V_{0,a} = \{v \in V_0 : a v \in V_0\}$. Any word $W$ on $V_{0,a}$ vanishing in $A_r$ vanishes in $Q_r$; translating its $F(\mathcal{Y}_r)$-proof by $a$ (using $a B_r \subseteq B_{r+1}$) shows that $a W$ vanishes in $Q_{r+1}$, hence in $A_{r+1}$, so pulling back by $\iota_r^{-1}$ shows that the word on $a V_{0,a}$ vanishes in $A_r$. Applying the symmetric translation by $a^{-1}$ (using $a^{-1} B_r \subseteq B_{r+1}$) proves the converse. Thus $(v \mapsto a v)_{v \in V_{0,a}}$ induces an isomorphism $\varphi_a \colon \br{V_{0,a}}_{A_r} \xrightarrow{\sim} \br{a V_{0,a}}_{A_r}$ between subgroups of~$A_r$. Form the multiple HNN extension
\[
  \widehat{S} = \br{A_r, x_1,\dots,x_d \mid x_i u x_i^{-1} = \varphi_{x_i}(u)\text{ for all } 1 \le i \le d,\ u \in \br{V_{0,x_i}}_{A_r}}.
\]
By Britton's lemma, $A_r \hookrightarrow \widehat{S}$ embeds injectively. Induction on suffix length of $h$ shows that every $(h,j) \in V_0$ satisfies $(h,j) = h (1,j) h^{-1}$ in $\widehat{S}$ (if $h = a h'$ with $a \in X^{\pm 1}$, then $h' \in V_0$ by suffix closure of $V_0$, so $(a h', j) = a (h',j) a^{-1} = h (1,j) h^{-1}$). Because the $r = 0$ collected rows already vanish in $A_0$, hence in $A_r$, sending $x_i \mapsto x_i$ and $z_j \mapsto (1,j) \in A_r$ defines a homomorphism $\psi \colon S \to \widehat{S}$ mapping $K$ onto a subgroup containing $A_r$ (since $V_0 \subset \psi(K)$ generates $A_r$). As $\rk(A_r) = q_r > 0$, we obtain $K \neq \{1\}$.
\end{proof}

\begin{remark}[Rank one and the role of the address guards]\label{rem:rank-one-guard}
The rank hypothesis is necessary. The second example concerns the isolation proof only.
\begin{enumerate}
\item At slot rank $d = 1$, the square split presentation $S = \br{x, z \mid [x,z]} \cong \Z^2$ is locally indicable with $K = \br{z} \cong \Z \neq \{1\}$, yet $S$ is abelian and contains no free subgroup of rank~$2$.
\item Replacing the guarded starts $(\w{xxxy},\w{yyyx})$ by single letters $(x,y)$ fails address isolation: already for $n = 1$, $M = 3$, and $\ell = 1$, the center $g^* = x$ with $v = x \cdot x^3 = x^4$ shares its prefix $x^3$ (including the first tail edge) with $g' = 1$ and $v' = x \cdot x^3 = x^4$. Here $M=3$ is attainable, for example with row $[x,z]$. This collision neither disproves free extension for shorter guards nor establishes a minimum length.
\end{enumerate}
\end{remark}

\section{Nonelementary parity-fold radius and fixed-width substitution}\label{sec:radius}

Say that a function of input byte or word length is \emph{elementary} if it is bounded above by an iterated exponential tower $\exp_2^{(h)}(p(L))$ of some fixed height $h \ge 0$ and polynomial $p(L)$. The next theorem shows that the first certifying radius $R$ of Proposition~\ref{prop:bits} admits no elementary upper bound even on exact rank-two, zero-ancilla ordinary Rooms at identity readout, and that projected first Fox derivatives together with all finite-group quotients cannot separate exact from inexact \texttt{Room(2,0)} tuples.

\begin{theorem}\label{thm:depth}
On exact ordinarily admissible $\mathrm{Room}(2,0)$ presentations at identity readout $W = (x,y)$ whose evaluated first Fox Jacobian in $\Z[F(x,y)]$ has slot block $I_2$ and tip block $-I_2$, the least radius $R \ge 0$ satisfying $P_R = 0$ in Proposition~\ref{prop:bits} admits no elementary upper bound in input word length. Moreover, there exists an inexact ordinarily admissible $\mathrm{Room}(2,0)$ presentation at identity readout $W = (x,y)$ having the same entire evaluated first Fox Jacobian $(I_2,-I_2)$ and the exact same homomorphisms into every finite group as the exact presentations.
\end{theorem}

This lower bound applies to the unmodified spelling-dependent test of Proposition~\ref{prop:bits}; it neither rules out non-elementary recursive bounds nor establishes a lower bound for procedures permitted to rewrite the rows before testing.

\begin{proof}
Consider Baumslag's one-relator group~\cite[pp.~497--498]{Baumslag1969}
\begin{equation}\label{eq:baumslag-words}
  D_0 = \br{z, T \mid B = z [b,z]^{-1}}, \qquad b = T z T^{-1},
\end{equation}
so that $B = 1$ is equivalent to $b z b^{-1} = z^2$. Recall that the van Kampen area $\Area_{D_0}(w)$ of a word $w \in \ncl{B}_{F(z,T)}$ is the least integer $A \ge 0$ such that $w = \prod_{s=1}^A g_s B^{\varepsilon_s} g_s^{-1}$ freely in $F(z,T)$ ($\varepsilon_s \in \{\pm 1\}$). Following Bridson's power-area sequence~\cite[\S6, Theorem~6.2 and Definition~6.4, pp.~18--19]{Bridson2015}, define recursively
\begin{align*}
  E_0 &= 1, \qquad E_{j+1} = 2^{E_j}, \qquad u_j = [z, V_j], \\
  V_0 &= z, \qquad V_j = (T V_{j-1} T^{-1}) z (T V_{j-1} T^{-1})^{-1}
\end{align*}
for $j \ge 1$. For $j\ge1$, counting the unreduced spellings by induction gives $|V_j| = 6 \cdot 2^j - 5$, $|u_j| = 12 \cdot 2^j - 8 = O(2^j)$, $\exp_z(u_j) = \exp_T(u_j) = 0$, and $V_j = z^{E_j}$ in $D_0$, so $u_j = 1$ in $D_0$.

\medskip\noindent\emph{Step 1: Direct cellular area bound $\Area_{D_0}(u_j^m) \ge E_j$ ($j \ge 1$, $m \neq 0$).}
To fix signs and indices explicitly, pass to the infinite cyclic cover of the presentation two-complex of $D_0$ corresponding to $\exp_T \colon D_0 \twoheadrightarrow \Z$ and collapse the lifted $T$-line tree to one vertex. Any van Kampen filling of $u_j^m$ lifts without changing its two-cell count to a filling over
\[
  \ker(\exp_T) = B_\infty = \bigl\langle a_i\ (i \in \Z) \;\big|\; r_i = a_{i+1} a_i a_{i+1}^{-1} a_i^{-2}\ (i \in \Z)\bigr\rangle,
\]
where $a_i = T^i z T^{-i}$ and $r_i = T^i B^{-1} T^{-i}$. Adjacent factors $G_i = \br{a_i,a_{i+1} \mid r_i} \cong \Z[1/2] \rtimes_2 \Z$ embed into $B_\infty$ by iterated amalgamation along the infinite cyclic subgroups $\br{a_i}$.

In the universal cover $\widetilde{K}(B_\infty)$, the cellular two-chain of any filling of a loop is unique: if a nonzero finite two-chain $\sum_{s,g} n_{s,g}\, g \cdot e_s^{(2)}$ had boundary zero, let $i \in \Z$ be the least index with $\alpha := \sum_{g \in B_\infty} n_{i,g} g \neq 0$ in $\Z[B_\infty]$. Because $a_i$ does not appear in $r_s$ for $s > i$, the $a_i$-edge boundary vanishes only if $\alpha (a_{i+1} - 1 - a_i) = 0$ in $\Z[B_\infty]$; projecting to a nonzero left-coset component $\beta \in \Z[G_i]$ of $\alpha$, the unique normal form $(q,k) \in \Z[1/2] \rtimes_2 \Z$ ($a_i = (1,0)$, $a_{i+1} = (0,1)$) implies that multiplying $\beta$ on the right by $a_{i+1}$ shifts the maximum $a_{i+1}$-height $k_{\max}$ in $\supp(\beta)$ to $k_{\max} + 1$, whereas $1 + a_i$ preserves height, preventing cancellation.

Write $a = a_0$, $b = a_1$, and $N = E_{j-1} \ge 1$. Lifted at basepoint~$1$, $T V_{j-1} T^{-1}$ lies in $\br{a_1,\dots,a_j}$ and deforms to $b^N$ using only cells $r_s$ with $s \ge 1$. Putting $\delta_N = b^N a b^{-N} a^{-2^N}$, free commutation of $a$ with $a^{2^N}$ in $F(a,b)$ gives the exact free-group identity
\[
  [a, b^N a b^{-N}] = a (\delta_N a^{2^N}) a^{-1} (a^{-2^N} \delta_N^{-1}) = (a \delta_N a^{-1}) \delta_N^{-1}.
\]
Inductive doubling $\delta_{k+1} = (b \delta_k b^{-1})(b a^{2^k} b^{-1} a^{-2^{k+1}})$ fills $\delta_N$ over $\br{a,b \mid r_0}$ with two-cells based at $a^{2^{k+1} l} b^k$ ($0 \le k < N$, $0 \le l < 2^{N-1-k}$), whose $k = 0$ slice is $\sum_{l=0}^{2^{N-1}-1} a^{2l}$. Multiplying on the left by $a - 1$ preserves $b$-height and produces $\sum_{l=0}^{2^{N-1}-1} (a^{2l+1} - a^{2l})$ at $b$-height~$0$: $2^N = E_j$ distinct group elements of $B_\infty$ with coefficients $\pm 1$. Because $u_j = 1$ in $B_\infty$, the unique two-chain of $u_j^m$ multiplies that of $u_j$ by~$m$, forcing $\ell^1$-norm---and hence $\Area_{D_0}(u_j^m)$---at least $|m| E_j \ge E_j$.

\medskip\noindent\emph{Step 2: Embedding into $\mathrm{Room}(2,0)$ and innermost $p$-band reduction.}
For any word $u \in F(z,T)$ with $\exp_z(u) = \exp_T(u) = 0$, define
\begin{equation}\label{eq:room-hu}
  H(u) = \br{z, T, h, p \mid B,\ p h p^{-1} = T^{-1} h,\ p u p^{-1} = h^{-1} u},
\end{equation}
where the two $p$-relations rewrite as $T = [h,p]$ and $h = [u,p]$. In $\mathrm{Room}(2,0) = F(x,y,p,q)$ at identity readout $q_{\id}(x) = q_{\id}(p) = x$, $q_{\id}(y) = q_{\id}(q) = y$, set $h = x p^{-1}$, $z = y q^{-1}$, $T = [h,p]$, and take the ordered row pair
\begin{equation}\label{eq:room-rows}
  r(u) = \bigl(h [u(z,T), p]^{-1},\ B(z,T)\bigr).
\end{equation}
Erasing tips ($p,q \mapsto 1$) sends $h \mapsto x$, $z \mapsto y$, $T \mapsto 1$, and $r(u) \mapsto (x,y)$, while readout ($p \mapsto x$, $q \mapsto y$) sends $h,z,T \mapsto 1$ and $r(u) \mapsto (1,1)$, so $r(u)$ is ordinarily admissible for $(x,y)$. Because $\exp_z(u) = \exp_T(u) = 0$ and $z,T,b$ map to~$1$ at readout, all readout-evaluated first Fox derivatives of $[u,p]$ and $[b,z]$ vanish, leaving $\overline{\partial r(u)} = (\overline{\partial(x p^{-1})},\overline{\partial(y q^{-1})})$, i.e.\ slot block $I_2$ and tip block $-I_2$. The basis change $x=h p$, $q=z^{-1} y$ with $p,y$ fixed identifies the row group with $H(u) * \br{y}$.

Specialize to $u = u_j$ ($j \ge 1$). Since $u_j = 1$ in $D_0$, the second $p$-relation in $H(u_j)$ forces $h = [1,p] = 1$, whence $T = [1,p] = 1$ and $B(z,1) = z = 1$; thus $H(u_j) = \br{p}$, the row group is $\br{p} * \br{y} = \br{x,y}$, and $r(u_j)$ is exact. These $p$-relations need not define an HNN extension: the first pair of side words contains the trivial element $u_j$ in the base, while the second pair is free. We claim that $\Area_{H(u_j)}(h^m) \ge E_j$ for every $m \in \Z \setminus \{0\}$. Take a least-area van Kampen diagram $\Delta$ over~\eqref{eq:room-hu} with boundary $h^m$. Since $h^m \neq 1$ in $D_0 * \br{h}$, $\Delta$ contains at least one $p$-cell; because $\partial\Delta$ has no $p$-edges, dual $p$-arcs form closed $p$-bands. Choose an innermost $p$-band $\mathcal{B}$ bounding an interior subdiagram $\Delta_0$ free of $p$-cells. Following parallel $p$-edges around $\mathcal{B}$, the two sides of $\mathcal{B}$ read the same cyclic formal word $W(\alpha_1,\alpha_2)$ evaluated on $(\alpha_1,\alpha_2) = (h, u_j)$ and on $(\beta_1,\beta_2) = (T^{-1} h, h^{-1} u_j)$. If $W$ reduced freely to~$1$ in the two-letter formal free group, both boundary loops of $\mathcal{B}$ would be freely trivial in $F(z,T,h)$, allowing excision of $\mathcal{B} \cup \Delta_0$ for strictly smaller area. We may therefore freely and cyclically reduce $W$ to a nonempty word, deleting inverse pairs and changing basepoint on the inner boundary without increasing its area. In $D_0 * \br{h}$, we have $u_j = 1$ and $T \in D_0$ of infinite order, so $(\beta_1,\beta_2) = (T^{-1} h, h^{-1})$ freely generates $\br{T,h} \cong F_2$; hence $W(\beta_1,\beta_2) \neq 1$ in $D_0 * \br{h}$ cannot bound the $p$-free subdiagram $\Delta_0$. Consequently $\partial\Delta_0$ reads $W(h, u_j)$. If $W$ uses no first letter, $\partial\Delta_0 = u_j^k$ ($k \neq 0$) requires at least $E_j$ $B$-cells by Step~1. Otherwise, since neither $B$ nor $u_j$ involves~$h$, the $h$-edges on $\partial\Delta_0$ pair across $\Delta_0$ without crossings; an innermost $h$-arc pinches off a nonempty formally reduced subword $u_j^k$ ($k \neq 0$) filled by $B$-cells alone, again costing at least $E_j$ cells.

In normalized defect letters $z_1 = p x^{-1} = h^{-1}$ and $z_2 = q y^{-1} = z^{-1}$, neither normalized row $\rho_1,\rho_2$ contains~$y$. Under the homomorphism $F(x,y,z_1,z_2) \to F(z,T,h,p)$ sending $y \mapsto 1$, $x \mapsto h p$, $z_1 \mapsto h^{-1}$, and $z_2 \mapsto z^{-1}$, reinstating $T$ at each occurrence of $[h,p]$ converts $\rho_2$ into $B$ using at most $1 + |B|$ cells and converts $\rho_1$ into $h C h^{-1}$, where $C=p u_j p^{-1}(h^{-1}u_j)^{-1}$ is the second $p$-relation, using at most $1 + 2|u_j|$ cells. Indeed $h[u_j,p]^{-1}=h p u_j p^{-1} u_j^{-1}$. The reinstatement uses $p h p^{-1}h^{-1}T=[h,p]^{-1}T$, the first $p$-relation. Putting $C_j = 1 + |B| + 2|u_j|$, every nonzero power $z_1^m$ ($m \neq 0$) has normalized area at least $L_j := E_j / C_j$.

\medskip\noindent\emph{Step 3: Private left cosets and all formal relations on $x,y,w$.}
Let $w = w_1$ be the universal word~\eqref{eq:univ-word} for $(\rho_1,\rho_2)$ ($n = 2$). We show that every nonempty freely reduced formal word $U \in F(x,y,\hat{w})$ vanishing in~$S$ under $\hat{w} \mapsto w$ has normalized area at least $L_j$. Projecting to $F(x,y)$ forces $U \in \ker(F(x,y,\hat{w}) \twoheadrightarrow F(x,y))$, so $U$ rewrites freely as a nonempty reduced product $\prod_{s=1}^q (g_s \hat{w} g_s^{-1})^{\varepsilon_s}$ ($g_s \in F(x,y)$). Rewriting a normalized van Kampen filling in the collected symbols $z_{g,i} = g z_i g^{-1}$ ($g \in F(x,y)$, $i \in \{1,2\}$) preserves cell count; because $\rho_1,\rho_2 \in F(x,z_1,z_2)$ omit~$y$, each $g$-translated normalized row uses symbols from the single left coset $g\br{x} \subset F(x,y)$, decomposing the collected presentation into a free product over left cosets $C \in F(x,y)/\br{x}$.

Suppose a nonempty reduced shift product $\Pi = \prod_{s=1}^q w_{g_s}^{\varepsilon_s}$ ($w_g = g w g^{-1}$) fills in area strictly below $L_j$, and minimize $q \ge 1$. Choose a center $g^*$ among $\{g_1,\dots,g_q\}$ of maximum reduced length $|g^*|$, choose $s^* \in \{\w{xxxy},\w{yyyx}\}$ avoiding cancellation with the end of $g^*$, and consider the factor of $w_{g^*}$ for defect index $1$, $a = y$, whose address is $g^* v^*$ with $v^* = s^* c_{11} y^M$. Because $g^* v^*$ is reduced of length $|g^*| + 4 + 2 + M$ and ends in~$y$, it is the unique shortest representative of its left coset $C^* = (g^* v^*)\br{x}$. Any site $(g' v')$ belonging to $C^*$ has $\mathrm{red}(g' v') \in (g^* v^*)\br{x}$, hence $|\mathrm{red}(g' v')| \ge |g^* v^*| = |g^*| + |v^*| \ge |g'| + |v'|$; thus zero cancellation occurs in $g' v'$, $|g'| = |g^*|$, the $x$-power difference vanishes because $g^* v^*$ ends in~$y$ and $|g' v'| = |g^* v^*|$, and $g' v' = g^* v^*$. Consequently, the symbol $r := z_{g^* v^*, 1}$ is the \emph{only} generator from the free factor $C^*$ appearing anywhere in $\Pi$, occurring once as $r^{\pm 1}$ in each occurrence of $w_{g^*}^{\pm 1}$ ($w_{g^*} = L_0 r R_0$ with $L_0, R_0$ omitting $C^*$) and nowhere in $w_g$ for $g \neq g^*$. Moreover, undoing collection and conjugating by $(g^* v^*)^{-1}$ shows that $r^m$ ($m \neq 0$) requires area at least $L_j$.

Separate the presentation two-complex of $C^*$ from the wedge of the remaining coset complexes by an interval~$I$, reading each factor from the midpoint of~$I$; a filling $\Delta$ of $\Pi$ with the same area exists by expanding the wedge point in the product of conjugated cells. Cut $\Delta$ transversely at an interior point of~$I$ near the $C^*$ endpoint and replace innermost circular preimages by constant discs without increasing area. The remaining transverse arcs partition the occurrences of $r^{\pm 1}$ along $\partial\Delta$ into noncrossing regions on the $C^*$ side, each bounding a word $r^m$ of area $< L_j$, forcing $m = 0$ on every region. Order the occurrences linearly from the start of the shift product. In this noncrossing partition choose a block of least span from first occurrence to last. It has at least two occurrences, and a gap between successive members would contain a whole smaller block. The block is therefore consecutive in linear order and contains a sign change. Between these adjacent opposite occurrences the intervening boundary segment is cut off by a constant separating arc and has filling area at most that of $\Delta$. This choice avoids pairing the last shift with the first. Between those two $C^*$-letters, the boundary reads $R_0 \Sigma_0 R_0^{-1}$ (from $w_{g^*} \Sigma_0 w_{g^*}^{-1}$) or $L_0^{-1} \Sigma_0 L_0$ (from $w_{g^*}^{-1} \Sigma_0 w_{g^*}$), where $\Sigma_0$ is a product of $q' < q$ shifts $w_g^{\pm 1}$ ($g \neq g^*$). Conjugating removes the buffer $R_0$ or $L_0^{-1}$ without adding cells; if $q' = 0$ this contradicts reducedness of $\Pi$, while $q' \ge 1$ contradicts minimality of~$q$.

\medskip\noindent\emph{Step 4: Two-sheet parity grammar from area to radius.}
At radius~$R$, let $N$ be the sum of the spellings' lengths across all displayed generators of $H_R$ ($X$, $w$, and $g c g^{-1}$ for $|g| \le R$, omitting empty even loops). Subdivide each generator loop into directed letter edges on disjoint interiors meeting at the basepoint~$o$, marking the final edge of~$w$ with parity~$1$ and all other edges with parity~$0$ (inverses carry the same parity). Lift to the two-sheeted cover on $Q \le 2(N + 1)$ states $(v,\epsilon)$ ($\epsilon \in \{0,1\}$). Close the set of reachable state pairs under empty paths of length~$0$, concatenation, and wrapping a reachable pair $(p,p')$ by matching inverse transitions $q \xrightarrow{a} p$ and $p' \xrightarrow{a^{-1}} q'$ (adding~$2$ to length). Every freely trivial walk from $(o,0)$ to $(o,1)$ is generated by these rules by decomposing at the first cancellation with its initial step. Since at most $Q^2$ ordered state pairs can become newly reachable, $P_R = 0$ (equivalently, an odd word in the displayed generators represents the identity, since the prescribed parity descends exactly when it vanishes on the relation kernel) yields a witnessing walk of length at most $2^{Q^2 + 1}$ (inductively $L_{t+1} \le \max(2 L_t, L_t + 2) \le 2^{t+2}$ with $L_0=0$ and $t + 1 \le Q^2$). Removing backtracking reads a product of at most $2^{Q^2+1}$ generators of $H_R$ freely equal to~$1$ in $F(x,y,z_1,z_2)$ and having odd $w$-exponent; passing to $F(x,y,\hat{w})$ by deleting the $g c g^{-1}$ factors leaves a formal word on $x,y,\hat{w}$ of odd $\hat{w}$-exponent (hence nonempty after free reduction) filled in normalized area at most $2^{Q^2+1}$. By Step~3,
\begin{equation}\label{eq:parity-area}
  2^{Q^2 + 1} \ge L_j = \frac{E_j}{C_j}.
\end{equation}
On the four-letter alphabet $\{x,y,z_1,z_2\}$, $|B_R| = 1 + 8(7^R-1)/6$ ($R \ge 1$), so $N$ is bounded by an exponential in~$R$ times a polynomial in~$R$ and the input length $|r(u_j)| = O(2^j)$. Any elementary upper bound on $R$ in $|r(u_j)|$ would compose with~\eqref{eq:parity-area} to bound $E_j$ by a fixed-height exponential tower in~$j$, impossible since $E_j = \exp_2^{(j)}(1)$.

\medskip\noindent\emph{Step 5: Unconditional inexact $\mathrm{Room}(2,0)$ mate.}
In~\eqref{eq:room-hu}--\eqref{eq:room-rows}, set instead $u = z B^{-1}$. Notice $\exp_z(B) = 1$ and $\exp_T(B) = 0$, so $\exp_z(u) = \exp_T(u) = 0$; hence $r(z B^{-1})$ is ordinarily admissible at identity readout $(x,y)$ with the same evaluated first Fox Jacobian $(I_2,-I_2)$. In $D_0$, $B = 1$ identifies $u$ with~$z$; viewing $D_0 = \br{b, z, T \mid b z b^{-1} = z^2,\ T z T^{-1} = b}$ as an HNN extension of $\BS(1,2) = \br{b,z \mid b z b^{-1} = z^2}$ shows that $z$ and $T$ have infinite order and $\br{z} \cap \br{T} = \{1\}$ (by $\exp_T$). Consequently, in $D_0 * \br{h}$, both $(h, z)$ and $(T^{-1} h, h^{-1} z)$ freely generate rank-two free subgroups (for the latter, $(T^{-1} h)(h^{-1} z) = T^{-1} z \in D_0$ has $T$-exponent $-1$, hence infinite order, while $T^{-1} h$ is a free factor generator after the invertible change $h\mapsto T^{-1}h$ fixing $D_0$). Therefore~\eqref{eq:room-hu} is a genuine HNN extension of $D_0 * \br{h}$ with stable letter~$p$; by Britton's lemma $D_0 \hookrightarrow H(z B^{-1})$ embeds, so $z \neq 1$ survives in $K$ and $r(z B^{-1})$ is inexact.

Finally, let $\varphi \colon H(z B^{-1}) * \br{y} \to Q$ be any homomorphism into a finite group~$Q$. In~$Q$, $\varphi(z)$ and its conjugate $\varphi(b) = \varphi(T)\varphi(z)\varphi(T)^{-1}$ have the same finite order $m \ge 1$ and satisfy $\varphi(b)\varphi(z)\varphi(b)^{-1} = \varphi(z)^2$. Thus $m$ is odd and $\varphi(z) = \varphi(b)^m \varphi(z) \varphi(b)^{-m} = \varphi(z)^{2^m}$, giving $2^m \equiv 1 \pmod{m}$. If $m > 1$, let $l \ge 3$ be the least prime divisor of~$m$; the multiplicative order of~$2$ modulo~$l$ divides $\gcd(m, l - 1) = 1$, impossible. Hence $m = 1$, forcing $\varphi(z) = 1$, then $\varphi(u) = 1$, $\varphi(h) = [\varphi(u),\varphi(p)] = 1$, and $\varphi(T) = 1$. Every finite-group assignment of $r(z B^{-1})$ therefore factors through $q_{\id}$ ($p \mapsto x$, $q \mapsto y$), agreeing identically with the exact systems $r(u_j)$.
\end{proof}

\begin{proposition}[Conditional fixed-width substitution]\label{prop:fixed}
Assume that for $n = d + m \ge 2$, every system of $n$ equations in $n$ unknowns over an arbitrary coefficient group whose exponent-sum matrix is $I_n$ embeds the coefficient group into the resulting quotient, as stated in~\cite[Theorem~1]{NS2026}. Then every exact ordinarily admissible tuple $\rho = (\rho_1,\dots,\rho_n)$ in $\mathrm{Room}(d,m)$ ($d \ge 1$, $d + m \ge 2$) for any readout $W \in F(X)^d$ admits an inexact ordinarily admissible mate $\tilde{\rho}$ in $\mathrm{Room}(d,m)$ with the same readout~$W$, the same width~$m$, the same entire evaluated first Fox Jacobian matrix in $\Z[F(X)]$, and identical homomorphisms into every finite group.
\end{proposition}

\begin{proof}
Write $s_1,\dots,s_n$ for the ordered slots $(X,A)$ and $p_1,\dots,p_d$ for the tips. Introduce $n$ fresh letters $H = (H_1,\dots,H_n)$ with $H_1 = h$ and $H_2 = z$, set $T = [h,p_1]$ and $u = z B(z,T)^{-1}$, and define $Q(H,p) = (Q_1,\dots,Q_n)$ in $F(H \cup P)$ by
\[
  Q_1 = h [u, p_1]^{-1}, \qquad Q_2 = B(z,T), \qquad Q_i = H_i \quad (3 \le i \le n).
\]
Notice that $Q(H,1) = H$ upon erasing tips $p_i \mapsto 1$, $Q(1,p) = 1$ upon setting $H_i \mapsto 1$, and the left Fox Jacobian of $Q$ evaluated at $H = 1$ in $(H,P)$-coordinates is $(I_n, 0)$. Define $\tilde{\rho}_i(s,p) = Q_i(\rho(s,p), p)$ for $1 \le i \le n$. Tip erasure gives $\eta(\tilde{\rho}) = Q(\eta(\rho), 1) = Q(s, 1) = s$, readout gives $q_W(\tilde{\rho}) = Q(q_W(\rho), W) = Q(1, W) = 1$, and Fox's substitution rule~\cite[(2.6), p.~552]{Fox1953} evaluated at $q_W$ (where $\rho \mapsto 1$) multiplies the Jacobian of $\rho$ on the left by $I_n$ and adds $0 \cdot \overline{\partial p} = 0$, preserving the entire evaluated Fox matrix. Any finite-group assignment of $\rho$ satisfies $\rho = 1$ and hence $Q(\rho,p) = 1$; conversely, the least-prime order argument of Theorem~\ref{thm:depth} (Step~5) applied to $Q_1 = Q_2 = 1$ forces $z = h = 1$ (and $Q_i = 1$ forces $H_i = 1$ for $i \ge 3$) in every finite quotient, so every finite-group assignment of $\tilde{\rho}$ satisfies $\rho = 1$ as well.

To prove inexactness, form the coefficient group
\[
  G_0 = F(H \cup P)/\ncl{Q_1,\dots,Q_n} \;\cong\; H(z B^{-1}) * F(p_2,\dots,p_d),
\]
in which $H_2 = z \neq 1$ by Step~5 of Theorem~\ref{thm:depth}. Adjoin the unknowns $s_1,\dots,s_n$ to $G_0$ subject to the $n$ equations $\rho_i(s,p) H_i^{-1} = 1$ ($1 \le i \le n$). Because $\rho$ erases tips to $(s_1,\dots,s_n)$, the exponent-sum matrix of these $n$ equations in the unknowns $(s_1,\dots,s_n)$ is $I_n$. By the assumed nonsingular-systems embedding~\cite[Theorem~1]{NS2026}, $G_0$ injects into the quotient of $G_0 * F(s_1,\dots,s_n)$ by $\ncl{\rho_1(s,p) H_1^{-1},\dots,\rho_n(s,p) H_n^{-1}}$, which by Tietze elimination of $H_i = \rho_i(s,p)$ is canonically isomorphic to $\mathrm{Room}(d,m)/\ncl{\tilde{\rho}_1,\dots,\tilde{\rho}_n}$. Since $H_2 = \rho_2(s,p)$ lies in $\ker(q_W)$ and equals $z \neq 1$ in $G_0$, the defect kernel of $\tilde{\rho}$ is nontrivial.
\end{proof}

\begin{example}[A short exact radius-one false positive and a linear-radius family]\label{ex:sigma}
In normalized defect coordinates $u = p x^{-1}$ and $v = q y^{-1}$ at identity readout $W = (x,y)$ on $\mathrm{Room}(2,0)$, put
\[
  \rho_1 = \w{UVUvuvyxVXY}, \qquad \rho_2 = \rho_1^{-1} x \rho_1 x^{-1} v^{-1}.
\]
Setting $p = q = 1$ ($u \mapsto X$, $v \mapsto Y$) reduces $\rho_1 \mapsto x$ and $\rho_2 \mapsto y$, while $u,v \mapsto 1$ kills both rows. Imposing $\rho_1 = \rho_2 = 1$ first forces $v = 1$ from $\rho_2$, after which $\rho_1$ collapses to $u^{-1} = 1$, so $(\rho_1,\rho_2)$ is exact. Nevertheless, direct signed Stallings folding confirms $P_0 = P_1 = 1$ even with all cyclic rotations included (a short finite-radius false positive for inexactness). More generally, for every target radius $R \ge 0$ with $N = 2R + 6$, the exact normalized pair $\rho_1^{(R)} = u^{N-1} V U^N X^N v x^N$, $\rho_2^{(R)} = (\rho_1^{(R)})^{-1} X \rho_1^{(R)} x V$ ($M = 6N + 4$) satisfies $P_R = 1$, as the following permutation action shows.
\end{example}

\begin{proof}[Proof for all radii]
Write $a,b$ for the displayed family of rows, and $t=x^{-1}$. Both rows are cyclically reduced. Erasing tips sends $(u,v)$ to $(X,Y)$ and the rows to $(x,y)$. Readout kills the rows. Setting $a=b=1$ forces $v=1$ and then $u=1$. Their slot counts are $2N,4N+2$.

Use right actions on the integers. Let $u$ add one. Put $B=[-R-1,R+1]\cap\Z$, $p_0=R+3$, $q_0=N+R+2$, $r_0=q_0+2N$. Let $v$ decrease every integer in $(p_0,q_0]$ by one, send $p_0$ to $r_0$, send $r_0$ to $q_0$, and fix all other integers. Both $v$ and $v'=u^N v u^{-(N-1)}$ fix $B$ pointwise. Add countably many spare cycles of each positive finite length and of bi-infinite type for $v$, taking $u=1$ there. Now $v'$ and $v$ have matching cycle counts even off $B$. Choose a permutation $\theta$ fixing $B$ with $\theta v\theta^{-1}=v'$ by matching each $v'$-cycle to a $v$-cycle in order. On $N$ copies indexed $0,\ldots,N-1$ take $u,v$ copywise. Let $t$ fix every copy of $B$ and advance one copy elsewhere, applying $\theta$ on wraparound. Thus $t^N v t^{-N}=v'$, so $a$ acts identically and $b$ acts as $v^{-1}$.

Every rotation of $b$ fixes $B$ in copy $1$. Indeed, starting at $i\in B$ apply the inverse of a prefix of $b=a^{-1}tat^{-1}v^{-1}$ and check that $v$ then fixes the point. For prefixes of $a$ the inverse-prefix coordinates are $i-j$ for $0\le j\le N-1$, or $(i+k)v-N+1$ for $0\le k\le N$, or $i$ itself, since $u^{N-1}v^{-1}u^{-N}=(v')^{-1}$. In the middle expression the jump at $i+k=p_0$ lands strictly between $q_0$ and $r_0$, and all other values are below $p_0$. All listed coordinates are fixed by $v$. Prefixes of $a^{-1}$ act as complementary prefixes of $a$ since $a$ acts identically. For the internal $a$ in $b$ there is also a following $t^{-1}$ in the inverse prefix, preserving the coordinate from copy $1$. The remaining endpoints stay in $B$.

Take copies of this action indexed by $(s,j)\in\Z\times\{0,\ldots,M-1\}$. Let $y$ fix all points except $i=\pm1$ in copy $1$, where it advances $j$ and on wraparound reverses $i$ and increases $s$ by one. From any root $(i,s,j)=(0,s,0)$ in copy $1$, every word of length at most $R$ stays in copy $1$ over $B$. Thus all conjugated rotations in the test fix every root, as do $x,y$. In each guard block of~\eqref{eq:univ-word}, the first conjugate of $u$ takes $i=0$ to $1$ before the inverse code. The repeated code cancels that inverse code between the two $u$-letters, $x$ fixes these coordinates, and $y^M$ takes $1$ to $-1$ on the next sheet. The second $u$ returns to zero. The $v$-terms fix the resulting root. Therefore $w_1$ translates $s$ by two. Half the displacement on roots, modulo two, is the required character.
\end{proof}

\begin{remark}[Quantifiers and non-implication for Andrews--Curtis equivalence]\label{rem:quantifiers-ac}
For a rank-$d$ trivial-group readout $W \in F(X)^d$ ($d \ge 2$), existence of an exact ordinarily admissible Room lift (under Corollary~\ref{cor:room-li}) translates by Proposition~\ref{prop:bits} to the existential assertion $\exists m \ge 0\,\exists r\,\exists R \ge 0$ such that $r$ is ordinarily admissible for~$W$ and $P_R(r) = 0$; its negation (\texttt{UniversalDefect} at $W = \AK(3)$) quantifies universally over all widths~$m$, all admissible tuples~$r$, and all radii~$R$. Any ordinary Andrews--Curtis reduction of $W$ to $(x_1,\dots,x_d)$ produces a zero-ancilla exact system by applying the same moves to $(p_1,\dots,p_d)$ with conjugators in $F(X)$ to obtain a basis $(X, U_1,\dots,U_d)$ with $q_W(U_i) = x_i$ and $\eta(U_i) = 1$, taking rows $x_i U_i^{-1}$. The test supplies no converse construction of an AC path. In the separate stable-monoid approach to $\AK(3)=(x^3y^{-4},xyx(yxy)^{-1})$, the unit condition must be accompanied by a stable equivalence of this tuple to its self-substitution. We use no such equivalence here.
\end{remark}

\section{Marked word stars with prescribed initial transfers}\label{sec:trees}

\begin{definition}\label{def:word-tree}
Let $(G, \mu)$ be a marked group ($\mu \in G$).
\begin{enumerate}
\item A \emph{finite word-labelled oriented tree} $\mathcal{T} = (V, E, t, w)$ consists of a \emph{finite} vertex set $V = \{t,x_1,\dots,x_n\}$ ($n \ge 0$) with distinguished root $t$, a set $E$ of $n$ directed edges forming an oriented tree on~$V$, and a word label $w_e \in F(V)$ on each directed edge $e = (u \to v) \in E$, defining the deficiency-one presentation
\[
  \pi_1^{\mathrm{pres}}(\mathcal{T}) = \bigl\langle V \;\big|\; v^{-1} w_e u w_e^{-1}\ (e = (u \to v) \in E)\bigr\rangle.
\]
When every edge in $E$ points outward from the root $t$ ($e_i = (t \to x_i)$ for $1 \le i \le n$), we call $\mathcal{T}$ a \emph{finite word star}. A \emph{finite exact marked word tree} (or \emph{star}) over $(G,\mu)$ is a finite word-labelled oriented tree $\mathcal{T}$ equipped with an isomorphism $\pi \colon \pi_1^{\mathrm{pres}}(\mathcal{T}) \xrightarrow{\sim} G$ satisfying $\pi(t) = \mu$.
\item In a finite word star on $V = \{t, x_1,\dots,x_n\}$, introduce the nonroot vertex-difference basis $Y = \{y_1,\dots,y_n\}$ via $y_i = x_i t^{-1}$ ($x_i = y_i t$, $y_{\mathrm{root}} = 1$). We use the filtration below for stars whose conjugating labels are words $f_i\in H=F(Y)$ in these differences. We call this the difference form. Arbitrary labels may also involve $t$. The construction in Subsection~\ref{subsec:star-construct} obtains difference form from a finite tree, allowing a change of vertices. In difference form $y_i=f_it f_i^{-1}t^{-1}$, equivalently
\begin{equation}\label{eq:star-hnn}
  t f_i t^{-1} = g_i, \qquad g_i := y_i^{-1} f_i \in H \qquad (1 \le i \le n).
\end{equation}
Let $f, g \colon F(\mathcal{E}) \to H$ be the homomorphisms on the free edge group $F(\mathcal{E}) = F(E_1,\dots,E_n)$ sending $E_i \mapsto f_i$ and $E_i \mapsto g_i$. The \emph{HNN transfer filtration} $(N_j)_{j \ge 0}$ in $H$ is defined inductively by
\begin{equation}\label{eq:transfer-rec}
  N_0 = \{1\}, \qquad N_{j+1} = \ncl{N_j,\ g(f^{-1}(N_j)),\ f(g^{-1}(N_j))}_H \qquad (j \ge 0).
\end{equation}
The \emph{linear transfer} applies the same recursion in $H^{\mathrm{ab}} \cong \Z^n$ to the abelianized maps $f^{\mathrm{ab}}, g^{\mathrm{ab}} \colon \Z^n \to \Z^n$.
\end{enumerate}
\end{definition}

For an earlier use of a difference group and forward and backward propagation of relations in labelled oriented trees, see Howie~\cite[pp.~277--279]{Howie1998}. His Theorem~1.1 treats trees of diameter at most three with single-letter labels. We use a normal-subgroup recursion with a fixed alphabet, without importing finite presentability from that result.

Every $N_j$ vanishes in $\pi_1^{\mathrm{pres}}(\mathcal{T})$ by induction on~$j$ because $t f(w) t^{-1} = g(w)$ in $\pi_1^{\mathrm{pres}}(\mathcal{T})$ for all $w \in F(\mathcal{E})$. Conversely, putting $N_\infty = \bigcup_{j \ge 0} N_j \trianglelefteq H$, any $w \in F(\mathcal{E})$ whose $f$-image lies in $N_\infty$ lies in $f^{-1}(N_j)$ for some finite~$j$ and hence has $g(w) \in N_{j+1} \subseteq N_\infty$, and symmetrically; thus $f$ and $g$ induce equal-kernel maps $F(\mathcal{E}) \to H/N_\infty$, so $H/N_\infty$ embeds into the HNN extension $\pi_1^{\mathrm{pres}}(\mathcal{T}) = \br{H, t \mid t f_i t^{-1} = g_i}$ by Britton's lemma, proving $N_\infty = \ker(H \to \pi_1^{\mathrm{pres}}(\mathcal{T}))$. Precomposing $(f,g)$ with any automorphism $\alpha \in \Aut(F(\mathcal{E}))$ leaves every subgroup $N_j \trianglelefteq H$ literally unchanged, while applying an automorphism $\beta \in \Aut(H)$ transports $N_j$ to $\beta(N_j)$.

\begin{theorem}\label{thm:star}
Suppose $(G,t_0)$ admits a \emph{finite} exact marked word tree and a surjective homomorphism $\theta \colon G \twoheadrightarrow A \rtimes_L \Z$ sending $t_0 \mapsto (0,1)$, where $A \neq 0$ is a torsion-free abelian group and $1 - L \colon A \to A$ is injective. Then for every pair of integers $d \ge 1$ and $k \ge 1$, there exist two finite word stars $\mathcal{S}_{\mathrm{ex}}$ and $\mathcal{S}_{\mathrm{inex}}$ on the same finite vertex set $V = \{t, x_1,\dots,x_N\}$ equipped with a common marking $\pi \colon F(V) \twoheadrightarrow G$ ($\pi(t) = t_0$) satisfying:
\begin{enumerate}
\item $\mathcal{S}_{\mathrm{ex}}$ is an exact marked word star for $(G,t_0)$, whereas $\mathcal{S}_{\mathrm{inex}}$ maps split-surjectively onto~$G$ with nontrivial acyclic kernel $K = \ker(\pi_1^{\mathrm{pres}}(\mathcal{S}_{\mathrm{inex}}) \twoheadrightarrow G)$ ($\widetilde{H}_i(K;\Z) = 0$ for all $i \ge 0$) such that every homomorphism from~$K$ into any finite group, any compact Hausdorff topological group, or any finite-dimensional linear group $\GL_m(\F)$ over an arbitrary field~$\F$ is trivial.
\item The ordered vertex images $\theta(\pi(v)) \in A \rtimes_L \Z$ ($v \in V$) coincide for both stars and are pairwise distinct. Moreover, in either star, no proper connected subtree having at least two vertices contains the alphabet supports of all its own freely reduced edge labels in $F(V)$.
\item In $F(V)$ the reduced star labels, both HNN side lists $(f_i)$ and $(g_i)$, and the star relators of $\mathcal{S}_{\mathrm{ex}}$ and $\mathcal{S}_{\mathrm{inex}}$ have identical evaluated iterated left Fox derivatives in $\Z G$ of every order $0 \le r \le k$. The same holds in $H=F(Y)$ for the labels and side lists. In the linear transfer on $H^{\mathrm{ab}}$ in the stripped coordinates of~\eqref{eq:block-coords}, the added coordinate block vanishes at step~$1$ in both stars.
\item Inside the same free group $H = F(Y)$, the HNN transfer towers satisfy $N_j(\mathcal{S}_{\mathrm{ex}}) = N_j(\mathcal{S}_{\mathrm{inex}})$ for all $0 \le j \le d$ and $N_{d+1}(\mathcal{S}_{\mathrm{ex}}) \neq N_{d+1}(\mathcal{S}_{\mathrm{inex}})$, with strict inclusion $N_d(\mathcal{S}_{\mathrm{inex}}) \subsetneq N_{d+1}(\mathcal{S}_{\mathrm{inex}})$. If, in addition, the image in~$G$ of the fixed anchored base subgroup $H_B \le H$ (constructed below before choosing $d,k$) is finitely presented, then there exists $s \ge 1$ independent of $d$ and $k$ such that for every $d \ge s$ and every $k \ge 1$, both transfer towers first stabilize at step $d + 1$.
\end{enumerate}
\end{theorem}

\subsection{Construction, label supports, and Fox-derivative agreement}\label{subsec:star-construct}

Start with a finite exact marked word tree $\mathcal{T}_0$ presenting $(G,t_0)$. Contract any edge whose reduced label is empty (identifying its endpoints), subdivide each remaining edge whose reduced label has length $r \ge 2$ into $r$ single-letter edges by introducing $r - 1$ intermediate vertices and using the letters in right-to-left order along the path, and reverse any edge labelled by an inverse letter $x_\lambda^{-1}$ (since $x_v = x_\lambda^{-1} x_u x_\lambda \iff x_u = x_\lambda x_v x_\lambda^{-1}$). These reversible Tietze moves yield a finite exact single-positive-letter tree on vertices $\{t\} \cup V_0$ where every edge has the form $u \xrightarrow{x_\lambda} v$ imposing $x_v = x_\lambda x_u x_\lambda^{-1}$. Here $x_v$ denotes the generator at vertex $v$, and $x_0$ will later denote a new anchor distinct from $t$. Put $y_v = x_v t^{-1}$ ($y_t = 1$, $x_v = y_v t$). Along the unique tree path from~$t$, define $f_v \in F(y_w : w \in V_0)$ recursively from $f_t = 1$ by setting $f_v = y_\lambda y_u^{-1} f_u$ across a forward edge $u \xrightarrow{x_\lambda} v$ and $f_u = y_u y_\lambda^{-1} f_v$ across a backward edge $u \xrightarrow{x_\lambda} v$ (where $v$ is closer to~$t$). Because $y_\lambda y_u^{-1} = x_\lambda x_u^{-1}$, the star identity $x_u = f_u t f_u^{-1}$ implies
\[
  f_v t f_v^{-1} = (x_\lambda x_u^{-1})(f_u t f_u^{-1})(x_u x_\lambda^{-1}) = (x_\lambda x_u^{-1}) x_u (x_u x_\lambda^{-1}) = x_\lambda x_u x_\lambda^{-1},
\]
and conversely on both forward and backward steps. Hence the equations $t f_v t^{-1} = g_v := y_v^{-1} f_v$ ($v \in V_0$) define a finite exact word star presenting $(G,t_0)$ (with star labels obtained from $f_v(y)$ via $y_w = x_w t^{-1}$).

Write $\bar{y} \in A$ for the $A$-component of $\theta(\pi(y)) \in A \times \{0\} \le A \rtimes_L \Z$, so $\theta(\pi(x_v)) = (\bar{y}_v, 1)$ and $\theta(\pi(t)) = (0,1)$. Because $A \neq 0$ and $1 - L$ is injective, $[(a,0),(0,1)] = ((1 - L)a, 0) \neq (0,0)$ for $a \in A \setminus \{0\}$, so $A \rtimes_L \Z$ is nonabelian; as $\{t\} \cup V_0$ generates~$G$, we have $V_0 \neq \varnothing$ and $\bar{y}_j \neq 0$ for some $j \in V_0$. If the list $0,(\bar{y}_i)_{i\in V_0}$ has repeated values in~$A$, adjoin one defining leaf $y_*$ with label $r = y_j^q$ and opposite side $s = y_*^{-1} r$ ($t r t^{-1} = s$, giving $\bar{y}_* = q(1 - L)\bar{y}_j$), choosing $q \ge 1$ so $\bar{y}_* \notin \{0\} \cup \{\bar{y}_i : i \in V_0\}$ (possible because $(1 - L)\bar{y}_j \neq 0$ and $A$ is torsion-free). Keeping $t$, $y_j$, and $y_*$ fixed, choose $m_i \ge 0$ successively for each $i \in V_0 \setminus \{j\}$ so that $\bar{y}_i + m_i(1 - L)\bar{r}$ avoids the finite set of already-assigned values in~$A$, and apply the invertible basis change $y'_i = r^{m_i} y_i s^{-m_i}$ ($y_i = r^{-m_i} y'_i s^{m_i}$) while multiplying the $i$-th relation $t f_i t^{-1} = g_i$ on the left by $t r^{m_i} t^{-1} = s^{m_i}$ to obtain $f'_i = r^{m_i} f_i$ and $g'_i = (y'_i)^{-1} f'_i = s^{m_i} g_i$, written in the new coordinates. Rename this separated finite exact star alphabet $Y_{\mathrm{sep}} = \{y_1,\dots,y_{n_1}\}$ ($n_1 \ge 1$), whose images $\bar{y}_1,\dots,\bar{y}_{n_1} \in A \setminus \{0\}$ are pairwise distinct.

Choose $q' \in \{1,2\}$ so that $c_0 = y_1^{q'} y_2\cdots y_{n_1} \in F(Y_{\mathrm{sep}})$ satisfies $\bar{c}_0 \neq 0$ in~$A$ (since $\bar{y}_1 \neq 0$, at least one of $\overline{c_0(1)}$ and $\overline{c_0(1)} + \bar{y}_1$ is nonzero), and put $c = c_0^{q''}$ with $q'' \ge 1$ chosen so that $(1 - L)\bar{c} = q''(1 - L)\bar{c}_0 \neq 0$ avoids $\{0,\bar{y}_1,\dots,\bar{y}_{n_1}\}$. Observe that $\exp_{y_i}(c) \neq 0$ for every $1 \le i \le n_1$. Adjoin an anchor leaf $y_0$ with HNN sides $(c, b_0)$, where $b_0 = y_0^{-1} c$ ($\bar{y}_0 = (1 - L)\bar{c}$). Denote this fixed finite exact anchored star by $B$ on $H_B = F(y_1,\dots,y_{n_1},y_0)$. Notice that $B$ and $H_B$ depend only on the initial tree and $\theta$, prior to $d$ and $k$.

Now fix $d, k \ge 1$ and adjoin $5 + 2d$ further vertices indexed in block order by $\mathcal{V}_{\mathrm{new}} = (p_1,p_2,p_3,p_4,z_{11},z_{12},\dots,z_{d1},z_{d2},e)$. Choose pairwise distinct integers $m_v \ge 2$ ($v \in \mathcal{V}_{\mathrm{new}}$) such that $m_v(1 - L)\bar{c} \notin \{0,\bar{y}_1,\dots,\bar{y}_{n_1},\bar{y}_0\}$ (skipping at most $n_1$ values, as $(1 - L)\bar{c} \neq 0$, $A$ is torsion-free, and $\bar{y}_0 = 1 \cdot (1 - L)\bar{c}$). With actual vertex differences $y'_v = x'_v t^{-1}$ on $H = F(Y_{\mathrm{sep}} \cup \{y_0\} \cup \{y'_v : v \in \mathcal{V}_{\mathrm{new}}\})$, define the invertible triangular basis change fixing $H_B$ and setting
\begin{equation}\label{eq:block-coords}
\begin{aligned}
  v &= c^{-m_v} y'_v b_0^{m_v} \iff y'_v = c^{m_v} v b_0^{-m_v}, \\
  (f'_v, g'_v) &= \bigl(c^{m_v} F_v,\ b_0^{m_v} G_v\bigr), \qquad G_v = v^{-1} F_v,
\end{aligned}
\end{equation}
so that $g'_v = (y'_v)^{-1} f'_v$ holds identically, and setting $v = 1$ gives $\bar{y}'_v = m_v(1 - L)\bar{c}$ (hence $x'_v \mapsto c^{m_v} t c^{-m_v}$ in~$G$). Writing $C_j(a,b) = [a^j, b]$ for $a,b$ in a pair $z_i = (z_{i1},z_{i2})$, define
\begin{equation}\label{eq:block-sides}
\begin{aligned}
  F_e &= F_{z_{d1}} = F_{z_{d2}} = 1, \qquad F_{z_{ij}} = C_j(z_{i+1}) \quad (1 \le i < d,\ j \in \{1,2\}), \\
  F_{p_j} &= C_j(z_1) W^j \quad (1 \le j \le 4),
\end{aligned}
\end{equation}
where $W = 1$ in $\mathcal{S}_{\mathrm{ex}}$, whereas in $\mathcal{S}_{\mathrm{inex}}$ we set $p_0 = 1$, $P_i = p_{i+1} p_i^{-1}$ ($0 \le i \le 3$), $\ad_a(b) = [a,b]$, and
\begin{equation}\label{eq:trigger-W}
\begin{aligned}
  U_i &= \ad_{P_i}^k(P_{i+1}) \quad (0 \le i \le 2), \\
  W &= (U_0 U_1^{-1})(U_1 U_2^{-1})^{-1} \in \gamma_{k+1} F(p_1,p_2,p_3,p_4).
\end{aligned}
\end{equation}
Finally, put $Q = \prod_{v \in \mathcal{V}_{\mathrm{new}} \setminus \{e\}} G_v$ in block order and $M_{\mathrm{com}} = [e, Q] = e Q e^{-1} Q^{-1}$, replace each pre-anchor label $f_i$ ($1 \le i \le n_1$) by $f^{\mathrm{mod}}_i = f_i M_{\mathrm{com}}$ (so its opposite side becomes $g^{\mathrm{mod}}_i = y_i^{-1} f_i M_{\mathrm{com}} = g_i M_{\mathrm{com}}$), and leave the anchor $(c, b_0)$ unchanged.

In the presented group of either star, multiplying the $e$-relation $t c^{m_e} t^{-1} = b_0^{m_e} e^{-1}$ by the $-m_e$-th power of the anchor relation $t c t^{-1} = b_0$ forces $e = 1$, hence $M_{\mathrm{com}} = 1$, restoring the exact anchored base~$B$ presenting~$G$. Next $z_d = (1,1)$, then inductively $z_{d-1},\dots,z_1$ vanish in descending order; when $W = 1$, $p_1,\dots,p_4$ also vanish, proving that $\mathcal{S}_{\mathrm{ex}}$ is exact for $(G,t_0)$, while killing all $v \in \mathcal{V}_{\mathrm{new}}$ defines a split surjection $\pi_1^{\mathrm{pres}}(\mathcal{S}_{\mathrm{inex}}) \twoheadrightarrow G$ (split by the exact inclusion of~$B$ with $M_{\mathrm{com}} = 1$ and $x'_v \mapsto c^{m_v} t c^{-m_v}$).

All vertex images $(0,1)$, $(\bar{y}_1,1),\dots,(\bar{y}_{n_1},1)$, $(\bar{y}_0,1)$, and $(m_v(1 - L)\bar{c},1)$ ($v \in \mathcal{V}_{\mathrm{new}}$) in $A \rtimes_L \Z$ are pairwise distinct by construction. For the support assertion of Theorem~\ref{thm:star}(2), note first that substituting $y_\beta = x_\beta t^{-1}$ into any freely reduced word $U(y) \in H$ cannot erase any nonroot letter $x_\beta$ present in $U(y)$, because sending $t \mapsto 1$ and $x_\beta \mapsto y_\beta$ projects $\mathrm{red}_x(U(x t^{-1}))$ back to $U(y)$. In $H$:
\begin{itemize}
\item the anchor label $c$ has $\exp_{y_i}(c) \neq 0$ for all $1 \le i \le n_1$;
\item for every $v \in \mathcal{V}_{\mathrm{new}}$, $F_v$ is a product of commutators, so $\exp(F_v) = 0$ on all letters of~$H$, whence $\exp_{y_i}(f'_v) = m_v \exp_{y_i}(c) \neq 0$ for all $1 \le i \le n_1$;
\item in every pre-anchor label
\[
  f^{\mathrm{mod}}_i = f_i(Y_{\mathrm{sep}}) c^{-m_e} y'_e \bigl(b_0^{m_e} Q b_0^{-m_e}\bigr) (y'_e)^{-1} c^{m_e} Q^{-1},
\]
neither $f_i$, $c$, $b_0$, nor $Q$ involves $(y'_e)^{\pm 1}$, while the subword $\Omega = b_0^{m_e} Q b_0^{-m_e}$ enclosed between $y'_e$ and $(y'_e)^{-1}$ satisfies $\exp_{y'_u}(\Omega) = -1 \neq 0$ for every $u \in \mathcal{V}_{\mathrm{new}} \setminus \{e\}$ and $\exp_{y_0}(\Omega) = \sum_{u \neq e} m_u > 0$. Thus $\mathrm{red}(\Omega)$ is nonempty, omits $y'_e$, and contains $y_0$ and every $y'_u$ ($u \neq e$); neither $y'_e$, $(y'_e)^{-1}$, nor any letter surviving in $\mathrm{red}(\Omega)$ can cancel in $\mathrm{red}(f^{\mathrm{mod}}_i)$.
\end{itemize}
Consequently, any connected subtree $\mathcal{T}'$ with at least two vertices contains the root~$t$ and at least one leaf; if closed under reduced label supports, containing $x_0$ or any $x'_v$ forces all $x_1,\dots,x_{n_1}$ ($n_1 \ge 1$), containing $x_1$ forces $x_0$ and all $x'_v$ ($v \in \mathcal{V}_{\mathrm{new}}$), and containing $x_0$ forces all $x_1,\dots,x_{n_1}$, so $\mathcal{T}'$ is the entire star.

For Theorem~\ref{thm:star}(3), let $I = \ker(\bar{\pi} \colon \Z F(V) \twoheadrightarrow \Z G)$ (or $\ker(\Z H \longrightarrow \Z G)$). Because every coordinate $v \in \mathcal{V}_{\mathrm{new}}$ maps to~$1$ in~$G$, we have $v - 1 \in I$; since $W \in \gamma_{k+1} F(p_1,\dots,p_4)$ and $[\alpha,\beta] - 1 = ((\alpha - 1)(\beta - 1) - (\beta - 1)(\alpha - 1))\alpha^{-1}\beta^{-1}$, induction on lower-central weight gives $W - 1 \in I^{k+1}$. Compare Fox~\cite[(4.1), p.~556]{Fox1953} for the augmentation ideal. Because $I$ is a two-sided ideal contained in $\ker(\varepsilon)$, every corresponding pair of labels, sides, or relators in $\mathcal{S}_{\mathrm{ex}}$ and $\mathcal{S}_{\mathrm{inex}}$ is congruent modulo $I^{k+1}$, and each left Fox derivation maps $I^r$ into $I^{r-1}$ ($r \ge 1$), so all derivatives of orders $0 \le r \le k$ lie in the same coset of $I$ and evaluate identically in $\Z G$. In the stripped $(H_B, \mathcal{V}_{\mathrm{new}})$ basis of~$H$ (after left multiplying edge $E'_v$ by $E_0^{-m_v}$), $M_{\mathrm{com}}$ and every $F_v$ abelianize to~$0$ while $G_v = v^{-1} F_v$ abelianizes to $-v$, so step~$1$ of the linear transfer kills the entire added block $\Z^{\mathcal{V}_{\mathrm{new}}}$ in one step.

\subsection{Equality through transfer level \texorpdfstring{$d$}{d} and divergence at \texorpdfstring{$d + 1$}{d + 1}}\label{subsec:first-unequal}

Apply the common coordinate automorphism $(H_B, \{y'_v\}) \leftrightarrow (H_B, \mathcal{V}_{\mathrm{new}})$ of~$H$, strip the anchor powers $E'_v \mapsto E_v := E_0^{-m_v} E'_v$ (sides $(F_v, G_v)$), and right-multiply each pre-anchor edge $E_i$ ($1 \le i \le n_1$) by the inverse of $[E_e^{-1}, \prod_{v \neq e} E_v]$ (whose sides are $(1, M_{\mathrm{com}})$ because $F_e = 1$ and $G_e = e^{-1}$). This simultaneous basis change on $F(\mathcal{E})$ preserves every transfer subgroup $N_j \trianglelefteq H$ and replaces the pre-anchor sides $(f_i M_{\mathrm{com}}, g_i M_{\mathrm{com}})$ by $(f_i M_{\mathrm{com}}, g_i)$, keeping anchor sides $(c, b_0)$ and block sides $(F_v, G_v)$.

In $F(\mathcal{V}_{\mathrm{new}})$, the block $G$-list $(G_v)_{v \in \mathcal{V}_{\mathrm{new}}}$ abelianizes to $-\id$ on $\Z^{5+2d}$, so its image has rank $5 + 2d$ and $F(E_v : v \in \mathcal{V}_{\mathrm{new}}) \to F(\mathcal{V}_{\mathrm{new}})$, $E_v \mapsto G_v$, is injective by Hopficity of finitely generated free groups. Likewise, the active block $F$-list omitting the three trivial edges $(E_{z_{d1}}, E_{z_{d2}}, E_e)$ remains injective even after projecting $p_1,\dots,p_4 \mapsto 1$: distinct pairs $z_{i+1}$ ($1 \le i < d$) and $z_1$ lie in disjoint free factors, and within a two-letter free group $F(a,b)$ the elements $a^j b a^{-j}$ ($j \ge 0$) belong to a Schreier free basis of $\ker(\exp_a)$, so the differences $C_j(a,b) = (a^j b a^{-j}) b^{-1}$ ($1 \le j \le 4$) are freely independent.

Introduce a fresh letter $u$ and set $f_B^* = (f_1 u,\dots,f_{n_1} u, c) \colon F(\mathcal{E}_B) \to H_B * \br{u}$. Because $Q \in F(\mathcal{V}_{\mathrm{new}} \setminus \{e\})$ is nontrivial (its abelianization sums $-v$ over $v \neq e$), free-product normal form in $F(\mathcal{V}_{\mathrm{new}} \setminus \{e\}) * \br{e}$ shows that for $D_0^*=H_B * F(\mathcal{V}_{\mathrm{new}} \setminus \{e\})$, the subgroup generated by $D_0^*$ and $e Q e^{-1}$ is $D_0^* *\br{e Q e^{-1}}$. Replacing the latter generator by $M_{\mathrm{com}} = (e Q e^{-1}) Q^{-1}$ gives another relative free generator in this subgroup. Thus $u\mapsto M_{\mathrm{com}}$ is freely independent over $D_0^*$ (which contains all active $F_v$). Consequently, $\ker(f)$ is normally generated by $\{E_{z_{d1}}, E_{z_{d2}}, E_e\}$ together with $\ker(f_B^*)$, while $\ker(g)$ is the normal closure in the full edge group of $\ker(g_B)$. At step~$1$, transferring $\{E_{z_{d1}}, E_{z_{d2}}, E_e\} \subset \ker(f)$ via $g$ kills $\{z_{d1}, z_{d2}, e\}$, which collapses $M_{\mathrm{com}} \mapsto 1$ and turns $f(\ker g_B)$ modulo $\ncl{e}$ into $f_B(\ker g_B)$. Define $D_1 = \ncl{g_B(\ker f_B^*), f_B(\ker g_B)}_{H_B}$ and let $D_{j+1} = \ncl{D_j, g_B(f_B^{-1}(D_j)), f_B(g_B^{-1}(D_j))}_{H_B}$ for $j \ge 1$. Since $B$-edges and block edges now map into separate free factors, induction on $1 \le j \le d$ yields in \emph{both} $\mathcal{S}_{\mathrm{ex}}$ and $\mathcal{S}_{\mathrm{inex}}$ the canonical identification
\begin{equation}\label{eq:tower-split}
  H / N_j \;\cong\; (H_B / D_j) * F(p_1,p_2,p_3,p_4,z_1,\dots,z_{d-j}) \qquad (1 \le j \le d):
\end{equation}
at each step $j < d$, the surviving $G$-list stays injective, the surviving active $F$-list omitting $z_{d-j}$ stays injective under $p_1,\dots,p_4 \mapsto 1$, only the pair $z_{d-j}$ has trivial $F$-image and is killed via~$g$, and previously killed block edges have $(1,1)$ on both sides. Thus $N_j(\mathcal{S}_{\mathrm{ex}}) = N_j(\mathcal{S}_{\mathrm{inex}})$ inside~$H$ for all $0 \le j \le d$.

At step $d + 1$, all $z_1,\dots,z_d,e$ lie in $N_d$, so on $(E_{p_1},\dots,E_{p_4})$ modulo $N_d$ the sides are $(1, p_j^{-1})$ in $\mathcal{S}_{\mathrm{ex}}$ and $(W^j, p_j^{-1} W^j)$ in $\mathcal{S}_{\mathrm{inex}}$ ($1 \le j \le 4$). Thus $N_{d+1}(\mathcal{S}_{\mathrm{ex}})$ kills $p_1,p_2,p_3,p_4$. In $\mathcal{S}_{\mathrm{inex}}$, to verify $W \neq 1$ and compute the quotient on $F(p_1,\dots,p_4)$, test the homomorphism $\psi \colon F(p_1,\dots,p_4) \to F(b,p)$ sending $p_j \mapsto b^j (p^{-1} b)^{-j}$ ($1 \le j \le 4$). Under $\psi$, we have $P_i = \psi(p_{i+1} p_i^{-1}) = b^i p b^{-i}$ ($0 \le i \le 3$), hence $U_i = b^i u b^{-i}$ with $u = \ad_p^k(b p b^{-1})$, and
\[
  \psi(W) = (u b u^{-1} b^{-1})(b u b u^{-1} b^{-2})^{-1} = [u b u^{-1}, b] = [h, b], \qquad h := u b u^{-1}.
\]
In $F(b,p)$, the pair $(p, b p b^{-1})$ is freely independent; because the centralizer of $p$ is $\br{p}$ and $\exp_p(\ad_p^r(b p b^{-1})) = 0$ for $r \ge 1$, induction on $k \ge 1$ shows $u \neq 1$ with $\exp_b(u) = 0$, so $h = u b u^{-1} \notin \br{b}$ and $\psi(W) = [h,b] \neq 1$. In particular $W \neq 1$ in $F(p_1,\dots,p_4)$, so $\ker(E_{p_j} \mapsto W^j)$ is normally generated by $E_{p_j} E_{p_1}^{-j}$ ($j = 2,3,4$). The surviving $g$-list still injects by abelianization and Hopficity. Already for $j = 2$, the transferred element, written modulo $N_d$ and lifted by deleting the killed letters,
\[
  w_{\mathrm{new}} := (p_2^{-1} W^2)(p_1^{-1} W)^{-2} \in N_{d+1}(\mathcal{S}_{\mathrm{inex}})
\]
is congruent to $g(E_{p_2} E_{p_1}^{-2})$ modulo $N_d$ and has abelianization $2[p_1] - [p_2] \neq 0$ in $F(p_1,\dots,p_4)^{\mathrm{ab}}$ (since $W \in [F(p),F(p)]$), proving $w_{\mathrm{new}} \in N_{d+1}(\mathcal{S}_{\mathrm{inex}}) \setminus N_d(\mathcal{S}_{\mathrm{inex}})$. Imposing $p_j^{-1} W^j = (p_1^{-1} W)^j$ ($j = 2,3,4$) and introducing $b = W$ with $p = p_1$ eliminates $p_2,p_3,p_4$ via $p_j = b^j (p^{-1} b)^{-j}$ and yields $H/N_{d+1}(\mathcal{S}_{\mathrm{inex}}) \cong (H_B/D_{d+1}) * J$, where
\begin{equation}\label{eq:terminal-J}
  J = \bigl\langle b, p \;\big|\; R(b,p) := h b h^{-1} b^{-2}\bigr\rangle, \qquad h = u b u^{-1}, \quad u = \ad_p^k(b p b^{-1}).
\end{equation}
Since $\exp_p(R) = 0$, the map $\exp_p \colon J \twoheadrightarrow \Z$ sends $p_1 = p \mapsto 1 \neq 0$, so $p_1 \in N_{d+1}(\mathcal{S}_{\mathrm{ex}}) \setminus N_{d+1}(\mathcal{S}_{\mathrm{inex}})$. Writing $u = b^\alpha v b^\beta$ where $v \neq 1$ begins and ends in $p^{\pm 1}$, the cyclic reduction of $R(b,p)$ is $v b v^{-1} b v b^{-1} v^{-1} b^{-2}$, which involves both $b$ and $p$; by Magnus' Freiheitssatz~\cite[\S1]{Magnus1930}, \cite[Theorem~1.3.1, p.~21]{LN2025}, $b$ has infinite order in~$J$, while $p^{-1} b$ has infinite order by $\exp_p(p^{-1} b) = -1 \neq 0$. Thus $(E_{p_j} \mapsto b^j)$ and $(E_{p_j} \mapsto (p^{-1} b)^j)$ have identical kernels in~$J$, so no later transfer step changes~$J$: $H/N_m(\mathcal{S}_{\mathrm{inex}}) \cong (H_B/D_m) * J$ for all $m \ge d + 1$.

Finally, suppose $G_B := \im(H_B \to G)$ is finitely presented. Because $H_B = F(y_1,\dots,y_{n_1},y_0)$ is finitely generated and $\bigcup_{j \ge 0} N_j(B) = \ker(H_B \twoheadrightarrow G_B)$ (by exactness of $B$ and the limit argument following Definition~\ref{def:word-tree}), $\ker(H_B \twoheadrightarrow G_B)$ is finitely normally generated in $H_B$ and therefore equals $N_{s_0}(B)$ for some finite $s_0 \ge 0$ depending only on~$B$. Specializing $u \mapsto 1$ sends $\ker(f_B^*) \subseteq \ker(f_B)$, giving $N_0(B) = \{1\} \le D_1 \le N_1(B)$ and inductively $N_{j-1}(B) \le D_j \le N_j(B)$ for all $j \ge 1$. Taking $s = \max(1, s_0)$, for every $d \ge s$ we have $d + 1 \ge s_0 + 1$, whence $N_{s_0}(B) \le N_d(B) \le D_{d+1} \le N_{d+1}(B) = N_{s_0}(B)$, so $D_{d+1} = D_{d+2} = \dots = N_{s_0}(B)$ and both full transfer towers first stabilize at $d + 1$. Each step through $d$ kills a previously surviving free pair. At $d+1$ the two strict changes follow from $p_1$ and $w_{\mathrm{new}}$, respectively.

\subsection{Acyclicity and universal finite, compact, and linear blindness of \texorpdfstring{$K$}{K}}\label{subsec:kernel-blind}

In $\pi_1^{\mathrm{pres}}(\mathcal{S}_{\mathrm{inex}})$, eliminating $e$ and $z_d,\dots,z_1$ leaves the exact anchored presentation of~$G$ together with $p_1,\dots,p_4$ subject to $t W^j t^{-1} = p_j^{-1} W^j$, i.e.\ $p_j = b^j t b^{-j} t^{-1}$ ($1 \le j \le 4$) where $b = W(p_1,\dots,p_4)$. Putting $p = p_1 = b t b^{-1} t^{-1}$ gives $P_i = p_{i+1} p_i^{-1} = b^i p b^{-i}$, so eliminating $p_1,\dots,p_4$ identifies $\pi_1^{\mathrm{pres}}(\mathcal{S}_{\mathrm{inex}}) \cong (G * \br{b})/\ncl{R(b, b t b^{-1} t^{-1})}$. Collecting $b_g = g b g^{-1}$ ($g \in G$) gives $g(b t b^{-1} t^{-1})g^{-1} = b_g b_{g t_0}^{-1}$ and presents $K = \ker(\pi_1^{\mathrm{pres}}(\mathcal{S}_{\mathrm{inex}}) \twoheadrightarrow G)$ as
\begin{equation}\label{eq:kernel-pres}
  K \;\cong\; \bigl\langle b_g\ (g \in G) \;\big|\; R(b_g,\, b_g b_{g t_0}^{-1})\ (g \in G)\bigr\rangle.
\end{equation}
Indeed the semidirect product of the displayed group with $G$ acting by left translation of indices recovers the total group by eliminating $b_g=g b_1 g^{-1}$ with $b_1=b$. On a single adjacent pair $(b,s) = (b_g, b_{g t_0})$, the free-basis substitution $p = b s^{-1}$ fixing~$b$ transforms $R(b,p)$ into $\widetilde{R}(b,s) = R(b, b s^{-1})$ with $\exp_b(\widetilde{R}) = -1$ and $\exp_s(\widetilde{R}) = 0$. Because $R(b,p)$ is not conjugate in $F(b,p)$ into $\br{b}$ and $(b,p) \leftrightarrow (b, b s^{-1})$ preserves $\br{b}$, the cyclic reduction of $\widetilde{R}(b,s)$ contains $s^{\pm 1}$ as well as $b^{\pm 1}$, and $\exp_b(\widetilde{R}) = -1$ excludes proper powers in $F(b,s)$. By Magnus' Freiheitssatz and Cockcroft's asphericity theorem~\cite[\S1]{Magnus1930}, \cite{Cockcroft1954}, \cite[Theorems~1.3.1 and~2.2.9, pp.~21 and~81]{LN2025}, the one-relator two-complex $X_1$ of $\br{b,s \mid \widetilde{R}(b,s)}$ is aspherical and both generator loops $\br{b} \cong \Z$ and $\br{s} \cong \Z$ inject into $\pi_1(X_1)$.

Because $\theta(t_0) = (0,1)$ has infinite order in $A \rtimes_L \Z$, $t_0$ has infinite order in~$G$, partitioning $G$ into infinite coset lines $C = g_0\br{t_0} = \{g_0 t_0^m : m \in \Z\}$. Along any finite interval $[m_1,m_2]$ of~$C$, gluing copies of $X_1$ along their $\pi_1$-injective boundary generator circles forms an iterated free product with amalgamation over~$\Z$ whose universal cover is a tree of contractible universal covers $\widetilde{X}_1$ joined along lines~$\mathbb{R}$, hence contractible; passing to the ascending union over $[m_1,m_2] \subset \Z$ by compact support of spheres shows that each line two-complex $X_C$ is aspherical and every $b_g$ has infinite order in $\pi_1(X_C)$. Wedging $X_C$ over $C \in G/\br{t_0}$ at the base vertex realizes the presentation complex $X_K$ of~\eqref{eq:kernel-pres} as a two-dimensional classifying space $K(K,1)$ in which every $b_g \neq 1$. Its cellular chain complex $0 \to C_2(X_K;\Z) \xrightarrow{\partial_2} C_1(X_K;\Z) \xrightarrow{0} \Z \to 0$ satisfies $\partial_2(e_g^{(2)}) = \exp_{b_g}(\widetilde{R})\,e_g^{(1)} + \exp_{b_{g t_0}}(\widetilde{R})\,e_{g t_0}^{(1)} = -e_g^{(1)}$, so $\partial_2 = -\id$ is an isomorphism and $\widetilde{H}_i(K;\Z) = \widetilde{H}_i(X_K;\Z) = 0$ for all $i \ge 0$.

Finally, in~$K$, each generator $b_g$ satisfies $h_g b_g h_g^{-1} = b_g^2$, where $h_g = u_g b_g u_g^{-1} \in K$ is \emph{conjugate to $b_g$ inside~$K$}. Let $\varphi \colon K \to \Gamma$ be any group homomorphism, and put $x = \varphi(b_g)$, $y = \varphi(h_g)$ (conjugate to~$x$ in $\varphi(K)$), so $y x y^{-1} = x^2$:
\begin{itemize}
\item If $\Gamma$ is finite (or more generally if $x$ has finite order $m \ge 1$ in~$\Gamma$), then its conjugate $y$ also has order~$m$, so $x = y^m x y^{-m} = x^{2^m}$ and $2^m \equiv 1 \pmod{m}$, forcing $m = 1$ and $x = 1$ by the least-prime-divisor argument of Theorem~\ref{thm:depth} (Step~5).
\item If $\Gamma = \GL_m(\F)$ over a field~$\F$, pass to an algebraic closure $\overline{\F}$. Conjugacy $y x y^{-1} = x^2$ equates the eigenvalue multisets $\{\lambda_1,\dots,\lambda_m\}$ and $\{\lambda_1^2,\dots,\lambda_m^2\}$ of $x$ in $\overline{\F}^\times$, so squaring permutes the finite set of eigenvalues and every $\lambda_i$ is a root of unity. Letting $N \ge 1$ be the least common multiple of their multiplicative orders, $x_1 := x^N = I_m + U$ is unipotent ($U^m = 0$) and still satisfies $y x_1 y^{-1} = x_1^2$. If $\operatorname{char}(\F) = p > 0$, then $x_1^{p^e} = I_m + U^{p^e} = I_m$ for $p^e \ge m$, so $x$ has finite order dividing $N p^e$ and therefore $x = I_m$. If $\operatorname{char}(\F) = 0$ and $U \neq 0$, the truncated logarithm $L_0 = \sum_{r=1}^{m-1} \frac{(-1)^{r-1}}{r} U^r \neq 0$ (inverted by $\sum_{r=0}^{m-1} \frac{1}{r!} L_0^r = I_m + U$) satisfies $y L_0 y^{-1} = \log(y x_1 y^{-1}) = \log(x_1^2) = 2 L_0$ in $\Q[U]/(U^m)$, making $2 \in \overline{\F}$ an eigenvalue of $\operatorname{Ad}_y$ on $M_m(\overline{\F})$; yet $y$ is conjugate to~$x$, so all eigenvalues of $y$ are $N$-th roots of unity, hence every eigenvalue $\mu_i \mu_j^{-1}$ of $\operatorname{Ad}_y$ is an $N$-th root of unity, contradicting $2^N \neq 1$. Thus $U = 0$, $x$ has finite order dividing~$N$, and $x = I_m$.
\item If $\Gamma$ is any compact Hausdorff topological group, continuous finite-dimensional unitary representations $\rho \colon \Gamma \to \mathrm{U}(m) \le \GL_m(\mathbb{C})$ separate the points of~$\Gamma$~\cite[Corollary~2.4(i)]{JT}. For each such $\rho$, the composite $\rho \circ \varphi \colon K \to \GL_m(\mathbb{C})$ is trivial by the linear case ($\F = \mathbb{C}$), whence $\varphi(b_g) = 1$ for all $g \in G$.
\end{itemize}
This completes the proof of Theorem~\ref{thm:star}. \qed

\subsection{Necessity of initial finiteness and explicit controls}\label{subsec:star-controls}

\begin{proposition}[Failure without initial finiteness]\label{prop:finiteness-sharp}
Let $I$ be an uncountable index set, and let $\mathcal{S}_I$ be the infinite word star on root~$t$ and leaves $\{x_i : i \in I\}$ with relations $x_i = (x_i t^{-1})^{-1} t (x_i t^{-1})$ ($i \in I$), equivalently $t y_i t^{-1} = y_i^2$ for $y_i = x_i t^{-1}$. Put $G_I = \pi_1^{\mathrm{pres}}(\mathcal{S}_I)$. Then $\mathcal{S}_I$ is tautologically an exact marked word star for $(G_I,t)$, and sending $t \mapsto (0,1)$ and $y_i \mapsto (1,0)$ for every $i \in I$ defines a surjective homomorphism $\theta_I \colon G_I \twoheadrightarrow \Z[1/2] \rtimes_2 \Z$ onto a semidirect product with $A = \Z[1/2] \neq 0$ torsion-free abelian and $1 - 2 = -1$ injective. Nevertheless, $G_I$ is uncountable, and \emph{no} word-labelled oriented tree (finite or infinite) whose presented group is isomorphic to $G_I$ can assign its vertices pairwise distinct images in $\Z[1/2] \rtimes_2 \Z$.
\end{proposition}

\begin{proof}
The group $G_I = \br{t, y_i\ (i \in I) \mid t y_i t^{-1} = y_i^2}$ is an HNN extension of the free group $F(y_i : i \in I)$ along the isomorphism $\br{y_i : i \in I} \xrightarrow{\sim} \br{y_i^2 : i \in I}$, $y_i \mapsto y_i^2$, so $F(y_i : i \in I) \hookrightarrow G_I$ embeds by Britton's lemma and $|G_I| \ge |I| > \aleph_0$. Because $\Z[1/2]$ is generated under conjugation by $(0,1)^{\pm 1}$ from $(1,0)$, $\theta_I$ is surjective. Any word-labelled oriented tree $\mathcal{T}$ presenting $G_I$ must have an uncountable vertex set~$V$, since a countable presentation generates a countable group; because $|\Z[1/2] \rtimes_2 \Z| = \aleph_0 < |V|$, no map $V \to \Z[1/2] \rtimes_2 \Z$ can be injective, ruling out conclusion~(2) of Theorem~\ref{thm:star}.
\end{proof}

\begin{example}[Explicit ten-vertex dyadic pair at $d = k = 1$]\label{ex:dyadic}
Take $G = \Z[1/2] \rtimes_2 \Z$ with root mark $t_0 = (0,1)$ and initial two-vertex exact star on $(t, x_2)$ ($y = x_2 t^{-1} \mapsto (1,0)$) having single HNN relation $t y^{-1} t^{-1} = y^{-2}$ ($f_1 = y^{-1}$, $g_1 = y^{-2}$). Since $\{0, 1\} \subset \Z[1/2]$ is already separated, no $y_*$ edge is needed ($n_1 = 1$). Choose anchor $c = y^2$ ($\bar{y}_0 = (1 - 2)(2) = -2$) and integer multipliers $m_v = 2,3,4,5,6,7,8$ in block order $(p_1,p_2,p_3,p_4,z_{11},z_{12},e)$ at $d = k = 1$, producing two $10$-vertex word stars whose height-one vertex images in $\Z[1/2] \rtimes_2 \Z$ have $A$-coordinates $(0, 1, -2, -4, -6, -8, -10, -12, -14, -16)$. On $H_B = F(y,y_0)$, both $f_B^* = (y^{-1} u, y^2)$ and $g_B = (y^{-2}, y_0^{-1} y^2)$ are injective, so $D_1 = \{1\}$, while $E_0 E_1^2 \in \ker(f_B)$ transfers to $y_0^{-1} y^{-2} \in N_1(B) = D_2$, identifying $H_B/N_1(B) \cong \br{y} \cong \Z$ ($s_0 = 1$, finitely presented). Both HNN transfer towers agree at steps~$0$ and~$1$ and first stabilize at step $d + 1 = 2$ with quotients $\Z$ and $\Z * J$ respectively. Expanding~\eqref{eq:block-coords}--\eqref{eq:trigger-W} in the $10$-vertex meridian alphabet yields freely reduced label lists of total lengths $3{,}548$ ($\mathcal{S}_{\mathrm{ex}}$) and $8{,}108$ ($\mathcal{S}_{\mathrm{inex}}$), verified in Section~\ref{sec:checks}.
\end{example}

\begin{proposition}[Marked free-by-cyclic controls and the open Boss $\w{AB}$ mark]\label{prop:free-by-cyclic-controls}
Let $G_{601} = F(a,b,c,d,e) \rtimes_P \Z$ with stable generator~$t$ and fiber automorphism $P(a,b,c,d,e) = (c,d,e,d A,e B)$, and identify $G_{601} \cong \br{\alpha, \beta \mid \w{BBBAAbaBABa}}$ (writing $\alpha,\beta$ as $\w{a},\w{b}$ in literal two-letter strings) via $\alpha \mapsto a t^{-4}$, $\beta \mapsto t$ and inverse fiber dictionary $(a,b,c,d,e) \mapsto (\w{abbbb},\w{BABabb},\w{babbb},\w{ABab},\w{bbabb})$.
\begin{enumerate}
\item For every height-one mark $\mu = w_0 t \in G_{601}$ ($w_0 \in F_5$), conjugation by $\mu$ acts on $F_5$ by $L_\mu = \operatorname{Ad}_{w_0} \circ P$, whose abelianization $L_\mu^{\mathrm{ab}} = P^{\mathrm{ab}}$ on $A = \Z^5$ satisfies $\ker(1 - P^{\mathrm{ab}}) = \{0\}$, and for any finite anchored star~$B$ over $(G_{601},\mu)$, the subgroup $\im(H_B \to G_{601}) \le F_5$ is a finitely generated free group and hence finitely presented.
\item Suppose for $r = w_0(\vec{\delta})\beta$ ($\vec{\delta}$ the five fiber dictionary words) that the two-row presentation $(\w{BBBAAbaBABa}, r)$ on $F(\alpha,\beta)$ reduces to a free basis of $F(\alpha,\beta)$ by cyclic reductions, row multiplications/inversions, and ambient Nielsen moves. Then lifting those operations while fixing a fresh root letter~$\tau$ and starting with the two rows $(\w{BBBAAbaBABa},r\tau^{-1})$ produces a finite exact marked word star for $(G_{601}, w_0 t)$. The $17$, $6$, $1{,}645$, and $10$ operations recorded in Section~\ref{sec:checks}, followed in each case by deletion of letters using a one-letter row, establish finite exact initial stars for the fiber marks $\w{BA}$, $\w{cA}$ (also realized below by an $81$-vertex star), $\w{eeb}$, and $\w{ae}$ (and hence for $\w{dda}$, transported to $\w{eeb}$ by the automorphism $\beta_0(a,b,c,d,e) = (b,c,d,e,d A)$ satisfying $\beta_0^2 = P$).
\item For the Boss fiber mark $\w{AB}$, conjugation in $G_{601}$ by $(\w{CeB}, 3)$ carries $(\w{AB}, 1)$ to $(\w{ab}, 1)$, and the $19$ recorded operations on $(\w{BBBAAbaBABa}, \w{abbbABabbb})$ terminate at $(\w{aaaBBBa}, \w{AbabAB})$, which is cyclically and Nielsen equivalent to the $\AK(3)$ relator pair rather than a free basis. In particular, this transport establishes \emph{no} initial exact marked word tree for $(G_{601}, \w{AB}\,t)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The inverse of $P$ sends the basis to $(\w{Db},\w{Ec},a,b,c)$. Write $L=\w{BBBAAbaBABa}$ and $\delta_s$ for the five dictionary words in order. For the map to the semidirect product, multiply by $(v,j)$ on the right of $(u,i)$ as $(uP^i(v),i+j)$. This gives $L\mapsto(1,0)$ and $\delta_s\mapsto(s,0)$ for all five letters. Conversely, $\beta\delta_s\beta^{-1}P(s)(\vec\delta)^{-1}$ freely reduces to the empty word except for $s=d$, when it gives $\w{bABaabbbAba}$, a cyclic conjugate of $L^{-1}$. Also $\delta_a\beta^{-4}=\alpha$. This proves the dictionary.

For (1), writing the fixed vector in column coordinates gives $a=-d$, $b=-e$, $c=a$, $d=b+d$, $e=c+e$, hence zero. The quotient with the required mark is obtained by abelianizing the fiber in the splitting with stable generator $\mu$ (so $\mu$, even for $w_0\ne1$, goes to $(0,1)$). All differences map to height zero in $G_{601}$. Their image subgroup in $F_5$ is free of finite rank by Nielsen--Schreier.

For (2) use the presentation on $\alpha,\beta,\tau$ with rows $L,r\tau^{-1}$. Lift every row operation and ambient automorphism through erasure of $\tau$, keeping the \emph{letter} $\tau$ fixed. For a cyclic rotation or cyclic reduction of an erased word, conjugate the full row by the corresponding word in the old letters. Each lifted operation is reversible. After a final change of basis and row ordering, the erased rows are $\alpha,\beta$. The full row erasing to $s$ is then
\[
 \Bigl(\prod_l u_{s,l}\tau^{\varepsilon_{s,l}}u_{s,l}^{-1}\Bigr)s,\qquad
 u_{s,l}\in F(\alpha,\beta),\quad \varepsilon_{s,l}=\pm1,
\]
by collecting the $\tau$-letters at their erased prefixes. Adjoin a leaf $x_{s,l}=u_{s,l}\tau u_{s,l}^{-1}$ for each occurrence. The rows now solve for $s=(\prod_l x_{s,l}^{\varepsilon_{s,l}})^{-1}$, so eliminating the two old generators leaves a word star with the required root. If an erased endpoint consists of a letter and a word reducing to the other letter up to sign after deleting the first, finish by deleting those occurrences one by one. Indeed $U s^\epsilon V$ becomes $UV$ by left multiplication by $U s^{-\epsilon} U^{-1}$ using the one-letter row. This uses row conjugation, multiplication and inversion. All four positive endpoints in Section~\ref{sec:checks} have this property. The map $\beta_0$ has inverse $(\w{Ec},a,b,c,d)$, squares to $P$ and takes $\w{dda}$ to $\w{eeb}$. It commutes with $P$ and thus extends fixing $t$.

Here is a separate verification of the vertex count for $\w{cA}$. Put $y=cA$, $\tau=yt$ and $Y_i=P^i(y)$. For $0\le i\le4$ the words are
\[
 \w{cA},\quad \w{eC},\quad \w{eBE},\quad \w{eBDbE},\quad \w{eBDabE}.
\]
They form a basis. Indeed $Y_2^{-1}Y_3Y_2=eDe^{-1}$, $Y_2^{-1}Y_3^{-1}Y_4Y_2=eae^{-1}$ and $Y_1Y_0=eA$. The product of the last two expressions gives $e$, hence one recovers all generators and uses Hopficity. Direct substitution gives
\[
 Y_5=Y_4^2 Y_2 Y_1 Y_0 Y_1^{-1}Y_2^{-1}Y_3^{-1}.
\]
Eliminate $Y_1,\ldots,Y_4$ by $Y_i=t^i y t^{-i}$ and put $t=y^{-1}\tau$. The last relation (left times inverse right) cyclically reduces, writing $\w{a},\w{t}$ locally for $y,\tau$, to $\w{AtaTaTaaTaaTaaTAtAAtAAtAtAA}$. With $M_i=y^i\tau y^{-i}$, collecting gives $L' y^{-1}$ where
\[
 L'=M_{-1}M_0^{-1}M_1^{-1}M_3^{-1}M_5^{-1}M_7^{-1}M_6M_4M_2M_1 .
\]
Define these $M_i$ successively from $M_0=\tau$ in both directions and eliminate $y=L'$. The eight edges $M_i\to M_{i+1}$, $-1\le i<7$, all have label $L'$. Subdivision gives $1+8\cdot10=81$ vertices. The path conversion in Subsection~\ref{subsec:star-construct} preserves this count.

For (3), the product rule above gives $\w{CeB}\,P^3(\w{AB})P(\w{CeB})^{-1}=\w{ab}$. After the recorded operations, exchange $a,b$ and invert the first row. The resulting words $\w{BaaaBBB}$ and $\w{BabaBA}$ rotate to $\w{aaaBBBB}$ and $\w{abaBAB}$. This endpoint is not a free basis since its first word is nonprimitive (its one-relator quotient maps onto the noncyclic free product $C_3*C_4$).
\end{proof}

\begin{remark}[Boundary with companion papers~\cite{MemStars2027,MemTrefoil2027}]\label{rem:h34-h38-separation}
In~\cite{MemStars2027}, one works over $(G_{601}, q_0)$ without requiring an initial exact tree: compatible labels on nine vertices yield a free $\Z G_{601}$-basis of $E/[E,E]$ with kernel surjecting onto $A_5$, and given a finite test family $\mathcal{T}$ beforehand one perturbs labels inside higher derived subgroups so maps to $\mathcal{T}$ and solvable groups factor through~$G$ while a product of finite simple groups $\prod_{p \in \mathcal{P}} \mathrm{PSL}_2(\F_p)$ for sufficiently large primes chosen afterward still detects the kernel. By contrast, Theorem~\ref{thm:star} requires an initial finite exact marked tree (available for $\w{BA}$, $\w{cA}$, $\w{eeb}$, $\w{dda}$, and $\w{ae}$ by Proposition~\ref{prop:free-by-cyclic-controls}(2), and not supplied here for $\w{AB}$) and produces a \emph{single} discrete star $\mathcal{S}_{\mathrm{inex}}$ whose nontrivial acyclic kernel has trivial image in \emph{all} finite, compact Hausdorff, and finite-dimensional linear groups at once. For nonzero powers of primitive targets the separate support minima are those of~\cite{MemTrefoil2027}. The two trefoil carrying rays and single-projection $\Z[F_2 \times F_2]$ cyclic-coset support minima ($3$ on $P_1$ and $\AK(3)$, $2$ after one conjugation of $P_1$) belong exclusively to~\cite{MemTrefoil2027}.
\end{remark}

\section{Verification, controls, and reproducibility}\label{sec:checks}

Tables~\ref{tab:split-controls} and~\ref{tab:star-controls} summarize the deterministic finite checks accompanying Sections~\ref{sec:word}--\ref{sec:trees}. We give the cut records below and distinguish the historical calibration data. All counts use free reduction. For the signed folds a state count is the number of vertices in the folded base graph, with relative parities stored alongside the vertex identifications.

\begin{table}[htbp]
\centering
\caption{Split-presentation, parity-fold, and area controls (Sections~\ref{sec:word}--\ref{sec:radius}).}\label{tab:split-controls}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.45cm}>{\raggedright\arraybackslash}p{1.45cm}rr>{\raggedright\arraybackslash}p{4.65cm}@{}}
\toprule
Control / system & Readout & $n, M$ & $|w_1|$ & Verified property\\
\midrule
\texttt{xy\_trivial} $(x P, y Q)$ & $(x,y)$ & $2, 2$ & $72$ & Exact; $P_0 = 0$ ($1$ state)\\
\texttt{conj} $(q x P Q, p y Q P)$ & $(x,y)$ & $2, 6$ & $136$ & Exact; without rotations bit $1$, with rotations $P_0=0$\\
\texttt{ac-00742\_AC} & \texttt{ac-00742} & $2, 68$ & $1{,}128$ & Exact lift from $10$-move path; $P_0 = 0$\\
\texttt{AK(2)\_AC} & $\AK(2)$ & $2, 196$ & $3{,}176$ & Exact lift from $16$-move path; $P_0 = 0$\\
\texttt{Sigma} (Example~\ref{ex:sigma}) & $(x,y)$ & $2, 16$ & $296$ & Exact; spurious odd character $P_0 = P_1 = 1$\\
Delayed family $R = 0,1,2$ & $(x,y)$ & $2, 6N{+}4$ & --- & Exact; $P_R = 1$ ($1{,}100$; $4{,}005$; $32{,}171$ states)\\
\texttt{AK3\_minlift} & $\AK(3)$ & $2, 82$ & $1{,}352$ & Inexact; $A_5$ witness where $w_1 \neq 1$\\
\texttt{AK3\_tinyGE2} & $\AK(3)$ & $2, 254$ & $4{,}104$ & Inexact, nonidentity tip block; $A_5$ witness $w_1 \neq 1$\\
\texttt{P1\_minlift} & $P_1$ & $2, 78$ & $1{,}288$ & Inexact; $A_5$ witness where $w_1 \neq 1$\\
Inexact $r(z B^{-1})$ (Thm.~\ref{thm:depth}) & $(x,y)$ & $2, 28$ & $488$ & Finite-blind inexact mate; $P_0 = 1$ ($1{,}219$ states)\\
Baumslag cells $N = 1,\dots,10$ & --- & --- & --- & $2(2^N - 1)$ signed cells in the strip difference; $2^N$ cells at height~$0$\\
SAIR split benchmark ($574 \times 2$) & $574$ pairs & $3, M$ & --- & Both split substitutions for each pair\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Marked word-star transfers and Andrews--Curtis calibration controls (Section~\ref{sec:trees}).}\label{tab:star-controls}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}p{2.25cm}>{\raggedright\arraybackslash}p{1.85cm}>{\raggedright\arraybackslash}p{1.85cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
Instance / control & Ambient / mark & Size / ops & Peak / letters & Outcome and scope\\
\midrule
$\mathcal{S}_{\mathrm{ex}}$ (Example~\ref{ex:dyadic}) & $\Z[1/2]\rtimes_2\Z$, $d{=}k{=}1$ & $10$ vertices & $3{,}548$ letters & Exact; $10$ distinct marks; $1$ closed subtree\\
$\mathcal{S}_{\mathrm{inex}}$ (Example~\ref{ex:dyadic}) & $\Z[1/2]\rtimes_2\Z$, $d{=}k{=}1$ & $10$ vertices & $8{,}108$ letters & Inexact; matches $J_{\mathrm{Fox}}$ and $N_0,N_1$; splits at $N_2$\\
Trigger $W$ ($k = 1,2,3,4$) & $F(p_1,\dots,p_4)$ & $|W| = 22..218$ & $|R_{\mathrm{cyc}}| = 33..285$ & Fox orders $\le k$ vanish for $W-1$ at $1$; all single sign flips caught\\
Tower layers $d \in \{1,2,4,9,19\}$ & Stripped block & $5 + 2d$ edges & --- & Side ranks after $d$ transfers $(0,4)$ vs.\ $(1,4)$, giving the next split\\
$G_{601}$ cut $\w{cA}$ & $(G_{601}, \w{cA}\,t)$ & $6$ ops, $81$ verts & --- & Separate exact $81$-vertex construction; Theorem~\ref{thm:star} applies\\
$G_{601}$ cuts $\w{BA}, \w{eeb}, \w{ae}$ & $(G_{601}, w_0 t)$ & $17;\ 1{,}645;\ 10$ ops & --- & One-letter row, then cleanup; yield finite exact stars\\
$G_{601}$ Boss transport $\w{AB} \to \w{ab}$ & $(G_{601}, \w{AB}\,t)$ & $19$ ops & --- & Ends at $(\w{aaaBBBa},\w{AbabAB})$; no tree follows\\
Hard controls $C(5)$; \texttt{ac-00742}; $\AK(2)$ & $F(x,y)^2$ & $499;\ 10;\ 16$ moves & peaks $201;\ 17;\ 14$ & Certified reductions to $(x,y)$\\
Escape controls $R_2, R_3, R_4$ & $F(x,y)^2$ & $9;\ 11;\ 13$ moves & peaks $15;\ 19;\ 23$ & $R_N=y^N x^2 Y^N X$, pair $(R_N,y R_N)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Reproducibility procedure and verification boundaries}
The cut data below give a finite proof of the positive examples of Proposition~\ref{prop:free-by-cyclic-controls}. The historical $C(5)$ and benchmark checks are supplementary.
\begin{enumerate}
\item \emph{Split tests.} Use $u=pW_1^{-1},v=qW_2^{-1}$. Substitute $p=uW_1,q=vW_2$ in each original row and freely reduce to obtain the spellings used for $M$. Build $w_1$ by~\eqref{eq:univ-word}. To compute a bit, start with loops on $x,y$, add all conjugated rotations from Proposition~\ref{prop:bits} with parity zero, then add $w_1$ with parity one. Identify the two endpoints of every pair of equally labelled edges leaving a common vertex, requiring their parity difference to equal the xor of the edge parities. Include inverse edges, propagating the parity change to incident edges at each identification. A forced odd difference at an identical vertex gives zero. Otherwise the deterministic folded graph realizes the character by reading loop parity. In particular applying this algorithm to Example~\ref{ex:sigma} gives $1$ at radii $0,1$. At the conjugated identity control the raw-row variant uses just the two normalized rows, without cyclic reduction or rotation.

For the two lifts from AC paths start the tip pair at $(p,q)$ and take rows $xU_1^{-1},yU_2^{-1}$ as in Remark~\ref{rem:quantifiers-ac}. An operation $ih$ acts on row $i=0,1$ (indexing the first row by zero). For current entries $A$ in that row and $B$ in the other, the symbols $\w{!},+,-,<,>$ replace $A$ by $A^{-1},AB,AB^{-1},B^{-1}A,BA$, respectively. A letter $h$ replaces $A$ by $hAh^{-1}$. The readouts and operations are
{\small
\begin{verbatim}
YYXyXYx,YXyXYxYXyx
1! 0y 1+ 0Y 0- 1x 0y 0! 0+ 1!
xxYYY,xyxYXY
1< 1Y 0X 1X 0+ 1Y 1x 1< 0X 0y 0+ 1Y 1- 0< 0- 1>
\end{verbatim}
}
For $(R_N,yR_N)$ apply $1-$, then $N$ copies of $0<$, two of $0X$, $N$ of $0>$ and two of $0x$. Peak counts refer to the sum of the two freely reduced lengths, including the input.

For the three $A_5$ tests use the following literal input pairs in order of appearance in Table~\ref{tab:split-controls}. Join continuation lines beginning with a space. The two readouts are $(\w{xxxYYYY},\w{xyxYXY})$ and $(\w{XYxYXyy},\w{XXYxyxY})$, the latter for the final pair.
{\footnotesize
\begin{verbatim}
xYXyyQYQYQxypYPXpQxy
yyyQYQYQxypYPXp

xYXyyQYQYQxypYPXpyyyyXXXYXqPxpyPYXqyqyqYYxypyyyyXXXYXyyQYQYQxypYPX
 pQxyxxxYYYYPxxxYYYYQxy
yyyQYQYQxypYPXpyyyyXXXYXqPxpyPYXqyqyqYYxypyyyyXXXYXyyQYQYQxypYPXpQ
 xyxxxYYYYPxxxYYYY

xYYxxQXXyPxqypYXyxpX
yxxqyqypYYxQXXyPYX
\end{verbatim}
}
Order the even permutations of $0,\ldots,4$ lexicographically by their images starting at index zero. Multiply by composition with the right permutation first. For $(x,y,p,q)$ use respectively
\[
 (1,3,31,10),\qquad (1,2,30,2),\qquad (0,3,15,12).
\]
Both rows evaluate to the identity in each case, and the $w_1$ images have indices $10,33,24$. In the first example $(1,1,4,0)$ also kills the rows but sends $u$ to index $3$ and $w_1$ to the identity. For the second pair, the exponent sums on $p,q$ are $(1,-4),(1,-3)$, so even the augmented tip matrix differs from $I_2$.

The historical split calibration used $(pW_1^{-1},qW_2^{-1},B(z,[s,z]))$ with $s=x,y$ and $B$ as in~\eqref{eq:baumslag-words}. After the substitution the first two entries are $u,v$ and the third is unchanged. Evaluating the packet at $u=v=1$ leaves four $z$-sites with distinct cosets modulo $\br{s}$ on the right. The first two raw rows need not satisfy ordinary tip erasure. This calibration tests only the substitutions.
\item \emph{Geometry and area.} For the guard test take the tuples $(n,M,\ell)=(1,1,1),(1,2,1),(2,1,2),(3,7,3),(4,14,1)$ and all centers in the radius-four ball on $x,y$, checking each outward prefix against centers of no greater length. For the separate coset test, take $n=2,3,7$, $M=1,5$, $\ell=1$ and centers of length $0,\ldots,3$ in a rank-three free group on $x,y$ and an extra letter. Use defect index $n-1$ and tail $y$. Each outward start gives a unique site coset among all translates from centers no longer than that center, by deleting terminal powers of $x$. This gives $6(2+10+50+250)=1872$ tests. These are address checks even for formal parameters $M<n$. In the strip calculation compute the boundary of the signed sum by tracing $b a b^{-1} a^{-2}$ from each indicated basepoint, comparing to the edge path of the commutator.

For the $52$ grammar checks mark only the last loop odd. The triples $(ab,b,a)$ and $(ab,ba,a)$ admit and exclude a freely trivial odd path respectively. For all ordered $s,t\in\{a,b,ab,aa,baB\}$ test $(s,t,st)$ and $(s,t,cstc^{-1})$ with the same respective outcomes, using the state-pair closure in Theorem~\ref{thm:depth}.
\item \emph{Word stars.} Form $W$ for $k=1,\ldots,4$, reduce and cyclically reduce $R$. One sign flip at any position of $W$ changes its abelianization by two in one coordinate. For a direct check through degree $k$, multiply the truncated noncommuting series $1+X_i$ for $p_i$ and $1-X_i+\cdots+(-X_i)^k$ for its inverse. For $W$ the product is $1$ through degree $k$. For the side ranks use $k=1$, omit $e$, and at each step delete the last killed pair from the source and target until only the four $p$-edges remain. Count unoriented edges minus vertices plus one in the two Stallings graphs. The last ranks in Table~\ref{tab:star-controls} describe these lists just before transfer $d+1$, not equalities of transfer subgroups. For Example~\ref{ex:dyadic} expand in the vertex alphabet, checking the closed subsets among all $511$ nonempty leaf sets. Evaluate using $(a,n)(b,m)=(a+2^n b,n+m)$, adding a positive derivative contribution at the prefix before a positive letter and a negative contribution just after a negative one. This gives the stated lengths and identical evaluated first derivatives for both labels and relators.
\end{enumerate}

\subsection*{Certificates for the marked cuts}
Start with $(L,w_0(\vec\delta)\beta)$ in the two-letter dictionary of Proposition~\ref{prop:free-by-cyclic-controls} and cyclically reduce both words, always by free reduction then deleting inverse end pairs. Each two-character code is a big-endian base-$40$ integer with digits $0$--$9$, $a$--$z$, $A$--$D$ in this order. Ignore line breaks within a record.
\begin{itemize}
\item For values below $1296$ decode $((2i+e)18+s)18+t$, with $i,e\in\{0,1\}$ and $0\le s,t<18$. Take row $i$ (zero-based), rotate it left by $s$, and append the other row, first inverting that other word if $e=1$ and then rotating it left by $t$. Cyclically reduce the product and store it in row $i$ only.
\item Codes $1296$ through $1300$ act on both rows. Substitute $(ab,b)$, $(aB,b)$, $(a,ba)$, $(a,bA)$ or $(b,a)$, respectively, and cyclically reduce.
\end{itemize}
In the printed order, the endpoints before any single-letter cleanup are
\[
 \begin{gathered}
 (\w{a},\w{BBAba}),\quad(\w{BaBBBAbbbbAB},\w{A}),\quad
 (\w{AbaBA},\w{b}),\\
 (\w{aaaBBBa},\w{AbabAB}),\quad (\w{b},\w{bABaa}).
 \end{gathered}
\]
{\footnotesize
\begin{verbatim}
BA
88wh8m03gawh041jwhwj03wgwg02wgwgwg
cA
aeg8whwhwhwh
ae
whwhwh0188whodwjwjwj
ab
04whwhwh8ahpwhwhgrodofwigdwh86wh87a0wk
eeb
whwhwhwh2a1Awh88cu015jwg5j3twjcteldC885B885B02885Bbbwgbydk2fwh2u6e6w8m6x5i6f
938rel5B885B0288wg00bbwg52aAwhbcd33uwh3a02ae461h2x6z04wh84wge0azbcehwg888787
3twh393awhcsey876wc7wheiwh2b5h3rwg01wg84wh5k6ycp6w1i6yd603046y2veAbueh6w3swi
9leBfewiay5z8485859Dwi2awi3o86wj1yca02873r51wh8801wgd789025287cr50wh2se1wi86
5D855D6c00bewj4n5i0Cwi05wi7aaedowiwiaB4k055gwj3p889A84dCeyeywg87cu1C86d6035l
8860535D3pwhbb526h5ybvejaw1B8636e32w5Dwi36wj6c5zcs6z4kwhfuwg84ctc7bxwicc2xwj
86873b5y6d6v0iwh88wgele3892w865C6h43d5ejeB5lbxbvek2t881j0436e3aA5D2t88ai872a
e32w865C045C6h8n8pwidn5486540586aBwh36c606wg06cocu0k89d2wh3p8a06bs1j87cb0252
538s4qd7881wwic6880i050403035lwgfuwh84eg9jei4C891i0387wjaw37wj431ewi1x06wi2x
eybsel6y3owi8ofdwi89wi3qco3bwj4D0504031w2ewj84widl89dpwidp11wjwjc688d4bswj84
04wj040Bwi2x8nd2bx6y2s114k05wi8o9A88fg6wbt8585fdwi4l0505050403eg5C8889dpeleD
1jwjey84wj2d033bwi78c6btwiwi3q060636wj2f84aewg9B86860m1C9mwh52wh78c6btwhwh8a
wh0A011Cwg37cowg0B0505841zwjag878747wi02wi789D86wic8a0wi882dwj85526g1h6gdm1z
wjdDc900bbezcs6wcqfdwieiwi1x4D852d4o03wj026fwj3oaf85fdc6wi6wcreB5C6y6yca0310
6ydlwg0544whwh3s2c6f6x8oaxwhcseCcr94dn3p44ekaj02azwh8m893qwgaf89425z6e6w6wa1
3qwie06ydkfcwidC87wi1k05861w43382swj044k1B9n9i46d3426u11whbcc7wg88wgd2bs8400
5h8adl0A50d285wj00wi5A8900wjcp0C1wwg055gwg87whd7whaB53wg2bc9e2aj872w865C6h0k
wh1x899nwi4kd68787wh861fe21w05850kwi5zwj5B012c6wcaej6u4lwh5A018qwhbebs112swi
88wjdp89wja08787wi1we31B0486wh2bwi8a1187cb3cwh5g05whezwg86aAwh6e016e6f8o04wg
3a029i5B2wwh035C038nezez2v028488ey6xd4ezwhd4wh879k4mwi85d3wjd34m018awi3784bu
0584424l0m1ywh5jbc5z3qwh5j028pwhbdcte3e30A2twi87wjdo88wjaycr2twi5i01wieCwj0j
05050505854C8odmdn034C874C85863o0505854C8586868686860jwgeBwh89dowh2g4q8754wg
2u009i012bwg86wh505Ac95y0C1fwic8ej856gcawi84dCdp1Bwi05862g3o884k8a2twh8aco01
wg00c700508900bx422xwj87d60286525l0k8pdnd68653865304865386871w88d789wg2f86wg
3u063c49wh8m2awh034D881B8687873t0486wg032awhwhc9e2awwg11040486532swh5y0404eg
dCbbbewgd73893dne1d65D87do2sdp84dpwi1B4p881f2fwj3o4D889BaBwi3p4Dwh0Awi3o4o3t
wi6cbsbtwi860Daxwgbfd7wjd72ywg1i0387wj9i1187bx024o893b051w54wiwi5g049Ceiwic7
babu4p2vwh8788afwg2d5j894n5B5k53bedoaf1i872xd2d6doe21jwj2d5B8qbawi87wi2w442s
wj4400bf522a899kwg9A858536wh2w2xwhcadC875Abtwh89wh1z4n3bwg5kwg84wh4p5Dc60nwj
393swiwi3o1z5k5C8naewibvbu931g1i5C1hwh93e19Baywhwh861iwhbf3p9Dwg0C8744wi2y1w
whd69Awi01ccbs2twj871zdk3pwj5A01af5y6c00856cwg2cc986ei5Cd2dowi8487110486wgak
2uwg380Bwh0A3pwhwh84ekwh87wh3a01009n1wwg891ic8wj863twiwi9l86c8ehwi3o04040302
4nwj84wic884codk10wj9D00ae84wj89wj1w06bw04wgcb871Awj4o0385cq8403014o0Dwj8p00
9i88wj8488wj1A52wg533owjai531x00wh5h0004100388ae84eg9jwhdD86whc7d3wg1fbb4C5y
0n039n470m3bwi8o9i88ek5A6e02c7dDbabbwiwi38062vwj2f5304whdDwg85aiwhd239wg4pwh
bw5ibtdl385i5j02028488dk5j90dodk875i3awh04wgdDwh86cpwh10038811wi05wh1f1Bwj88
wic6aBwi4owj1w4C0nwhaw88e25icqdDwhc8861xwh4385wi3p84bu2cwh4n02whe1wg0k000000
84438ncpcq044386432cwhbtd4ahwg0j000084432cwh500101dnd5aAaywgc92w1ywjbb85bt84
dk4Dbuwi0B002cwjdmaxwiwiajbxwh0i85bv2b06wi44871B85474k002bwi87dnwjwj8796011f
wg06932uwj392wwj2d029B5hwg1ic7c9wg0k8484dk4Dc8d4d42t4l2v8owi9k0lwg2t38whwh3r
a0d5wh86wh9436wi87bvwjbv043c87wi030B42whwh4DaA87d54n5103454o4k424kcawjbb0m87
awwh2s2e2xwiaebcwg0l8888cs44bbc72c448mafwiwi2g3cwh0owi100iwi1084wi91381zwh46
axazwj0k8484c63p003p3q3q39af3pwj10axwj388437wj10afwj2u842twj109Bwj2c842bwj10
021hwjwj02wjwj02wjwjwj
\end{verbatim}
}
The short cut records and the long $\w{eeb}$ record are elementary free-word checks. No formal proof of the new exactness tests or of the cut certificates is claimed.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}